\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,mathtools,booktabs}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,centering,headsep=17pt]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194B65}
\definecolor{warm}{HTML}{A2441C}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The exact asymptotic for the Favard length of the four-corner Cantor set},
 pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Orthogonal projections of deterministic square approximants}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\K}{\mathcal C}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\av}[1]{\left\langle #1\right\rangle_a}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\code}[1]{\textnormal{\small\texttt{\detokenize{#1}}}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dif}{\mathcal L}

\newcommand{\mc}{\mathcal}
\newcommand{\norm}[1]{\lVert #1\rVert}

\allowdisplaybreaks[1]
\title[Favard length of the four-corner Cantor set]{The exact asymptotic for the Favard length\\ of the four-corner Cantor set}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  \vskip 12pt
  \author@andify\authors
  {\normalsize\scshape\authors\par}
  \vskip 5pt
  {\footnotesize
   \textsuperscript{1}School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
   \textsuperscript{2}School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
  \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\date{}
\begin{document}
\begin{abstract}
Let $K_n=C_n\times C_n$ be the union of the $4^n$ closed squares at stage $n$ of the four-corner Cantor construction in the unit square. The mean length of its orthogonal projections is asymptotic to $\K\,n^{-1}\log n$, where
$\K=(18/\pi)\sum_{j\ge0}8^{-j}(1+16^{-j}/4)^{-3/2}$.
On $[1/2,1]$ the measures $(n/\log n)|C_n+tC_n|\dd t$ converge weakly to $(9/4)\delta_{1/2}$. We obtain this mass from a Laplace transform estimate for the covering multiplicity and a separate estimate for the part of the support with small multiplicity. On each $[c,1]$ with $c>1/2$, an integrable bound for reciprocal energy increments and a cubic moment estimate give a lower-order contribution. The main asymptotic theorem, including the exact coefficient and its numerical enclosure, is formalized in Lean~4. The paper derives the directional limits and describes how finite certificates enter the proof.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Let $C_0=[0,1]$, put $C_{n+1}=\tfrac14 C_n\cup\tfrac14(C_n+3)$ and write
$K_n=C_n\times C_n$. For a compact set $E\subset\R^2$ let
$\pi_\theta E=\{x\cos\theta+y\sin\theta:(x,y)\in E\}$. We use Lebesgue length and the angular mean
\[
 F_n=\frac1\pi\int_0^\pi|\pi_\theta K_n|\dd\theta .
\]
All logarithms without a subscript are natural. The coefficient below corresponds to an initial square of side one and to the angular mean over a half-turn.

\begin{thm}\label{thm:main}
For the deterministic four-corner approximants,
\begin{equation}\label{eq:main}
 \lim_{n\to\infty}\frac{n F_n}{\log n}
 =\K=\frac{18}{\pi}\sum_{j=0}^\infty
 \frac{8^{-j}}{(1+16^{-j}/4)^{3/2}} .
\end{equation}
In particular $F_n\sim\K\,n^{-1}\log n$, and there are absolute constants $0<c<B$ such that
$c(\log n)/n\le F_n\le B(\log n)/n$ for every integer $n\ge2$.
The constant satisfies
\[
 4.90166747677412907822 <\K<4.90166747677412907823 .
\]
\end{thm}

A projection at a single exceptional angle can be long at every stage.
For example, the four maps defining $(C_n+\tfrac12 C_n)/(3/2)$ have the four consecutive base-four digits. The projected set fills its hull.
The relevant question for the mean is how much length persists as one moves away from this angle. Put $L_n(t)=|C_n+tC_n|$. On the side $t=1/2+h$, the quantity $nhL_n(t)$ approaches $9/4$ in mean on a long sequence of shrinking intervals. Each factor of two in $h$ then contributes $(9/4)\log 2$ to the integral of $nL_n$. This is the source of the logarithm.

\subsection{Background and normalization}
Let $K=\bigcap_n K_n$. This set has finite positive one-dimensional Hausdorff measure and is purely unrectifiable. By the Besicovitch projection theorem, $|\pi_\theta K|=0$ for almost every $\theta$ \cite[pp.~473--474]{PS}. The compact sets $\pi_\theta K_n$ decrease to $\pi_\theta K$, so dominated convergence gives $F_n\to0$. A quantitative lower bound $F_n\gtrsim 1/n$ follows from Mattila's projection estimate \cite[1.4]{Mattila}, as observed in \cite[p.~474]{PS}.

The convention in \cite[Eq.~(1.1)]{BV} and \cite[Eq.~(1.1)]{NPV} gives exactly $F_n$. The unaveraged integral in \cite[p.~473]{PS} equals $\pi F_n$. For the corresponding line experiment take the unit normal uniformly in a half-circle and, independently, take the signed distance from the centre of the square uniformly in $[-R,R]$, with $R\ge1/\sqrt2$. At each angle the offsets that hit $K_n$ have length $|\pi_\theta K_n|$. Hence the hit probability is $F_n/(2R)$, in particular $F_n/(2\sqrt2)$ for the range used in \cite{BV,NPV}. Choosing the origin as reference point and $R=\sqrt2$ also contains every possible projection. Folding the signed offsets into nonnegative radii and a full circle of normals gives the long-needle convention in \cite[pp.~473--474]{PS}.
Peres and Solomyak \cite[Theorem 1.1]{PS} gave a quantitative upper bound of the form $C\exp(-a\log_* n)$, where $\log_*$ denotes the iterated logarithm. Nazarov, Peres and Volberg \cite{NPV} proved $F_n\lesssim_\varepsilon n^{-1/6+\varepsilon}$ for every $\varepsilon>0$. Bateman and Volberg \cite{BV} proved the lower bound $F_n\gtrsim(\log n)/n$ by exploiting directions close to an interval projection. Their lower bound already rules out decay of order $1/n$.

Marshall \cite[Remark 2.4 and Theorem 8.3]{Marshall} obtained the exponent $1/5-\varepsilon$ for the $4^{-n}$-neighborhood of the limiting four-corner set. The neighborhood and the square approximant admit covers by boundedly many translates of each other. This comparison transfers the decay exponent but leaves the coefficient undetermined. Lin's separate Lean development \cite{Lin} reports an upper bound with exponent $156307/625000$ for the square approximants. These power estimates play no role in the proof below. For random constructions, Chang, Shmerkin and Suomala \cite{CSS} obtain sharp decay laws under hypotheses on the random choices. Here the set is fixed. Probabilities below describe uniform addresses and integration over the projected line.

\subsection{Where the length is concentrated}
There is a useful way to retain the direction information lost in the scalar mean. Set $s_j=4^{-j}/2$. The following consequence of the proof uses weak convergence of finite measures on compact intervals.

\begin{cor}\label{cor:atoms}
On the basic slope interval $[1/2,1]$ and on the full octant $[0,1]$, respectively,
\begin{align}
 \frac n{\log n}L_n(t)\dd t &\ \rightharpoonup\ \frac94\delta_{1/2},
 \label{eq:basicweak}\\
 \frac n{\log n}L_n(s)\dd s &\ \rightharpoonup\ \frac92\sum_{j\ge0}8^{-j}\delta_{s_j}.
 \label{eq:octant}
\end{align}
More precisely, for $0<\alpha<\beta<1$,
\begin{equation}\label{eq:logwindow}
 \lim_{n\to\infty}\frac n{\log n}
 \int_{n^{-\beta}}^{n^{-\alpha}}L_n(1/2+h)\dd h
 =\frac94(\beta-\alpha).
\end{equation}
\end{cor}

The atom at $1/2$ has twice the mass in \eqref{eq:octant} because the second interval includes slopes below $1/2$. The geometric factors $8^{-j}$ account for the remaining copies. The conversion from slope to angle supplies the weight $(1+s_j^2)^{-3/2}$ in \eqref{eq:main}.

\subsection{Organization of the proof}
Section~\ref{sec:reduction} reduces both conclusions to three estimates on $[1/2,1]$. A localized second moment and a stopping argument give the uniform estimate needed at the ends of the range of scales. The leading term requires sharper information. We use signed changes of the count to estimate its Laplace transform, then control the loss as the transform is replaced by the support. A separate cubic estimate on large sets of angles excludes a leading contribution from fixed intervals away from $1/2$.

Theorem~\ref{thm:main} has a complete Lean~4 proof, from the definitions of the sets and angular mean through the analytic estimates to the numerical enclosure. In the mathematical exposition we treat separately the part that uses a large family of rational inequalities. We isolate the precise statement they establish in Proposition~\ref{prop:compact}, explain the analytic criteria and the interval cover in Section~\ref{sec:cert}, and give the corresponding formal declarations in Section~\ref{sec:formal}. The \href{https://github.com/alizeisnotalice/four-corner-favard-lean}{Lean repository} supplies the full certificate proofs. The two weak limits and the logarithmic window in Corollary~\ref{cor:atoms} are deduced here by testing and summation.

\section{From one slope interval to the angular mean}\label{sec:reduction}

On $1/2\le t\le1$ write
\[
 h=t-\tfrac12,\qquad z=\frac{t}{1+t},\qquad p=\frac{h}{1+t}=\frac{3z-1}{2},
 \qquad P_n(t)=\frac{L_n(t)}{1+t}.
\]
Thus $P_n$ is the fraction of the hull covered. For any $0<a\le1/4$ write
$I_a=[1/2+a,1/2+2a]$ and $\av{f}=a^{-1}\int_{I_a} f(t)\dd t$.
The \emph{window} for an exponent $0<\gamma<1/2$ is
\begin{equation}\label{eq:window}
               n^{-1+\gamma}\le a\le n^{-\gamma}.
\end{equation}
In assertions on this window all errors are uniform in real $a$ for each fixed $\gamma$.

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Notation & Meaning & Definition\\
\midrule
$L_n(t),\,P_n(t)$ & Projected length and fraction of the hull covered & \S\S\ref{sec:intro}, \ref{sec:reduction}\\
$z=t/(1+t),\,u=3z$ & Normalized slope parameter and first interior digit & \S\S\ref{sec:reduction}, \hyperref[sec:count]{\ref*{sec:energy}}\\
$h=t-1/2,\,p=h/(1+t)$ & Slope displacement and length of the first overlap & \S\ref{sec:reduction}\\
$I_a,\,\av{\cdot}$ & Slope interval of width $a$ and its uniform average & \S\ref{sec:reduction}\\
$Z_j,\, S_j$ & Multiplicity in the unit hull and its positive set & \S\S\hyperref[sec:count]{\ref*{sec:energy}}, \hyperref[sec:small]{\ref*{sec:laplace}}\\
$\mu_t$ & Law of a projected infinite address in the unit hull & \S\hyperref[sec:count]{\ref*{sec:energy}}\\
$E_j,\,D_j$ & Second moment and half its increment & \S\hyperref[sec:count]{\ref*{sec:energy}}\\
$D$ & Almost everywhere limit of $D_j$ & Lemma~\ref{lem:local}\\
$\dif_u,\,\varphi$ & Transfer operator and tent $(1-|x|)_+$ & \eqref{eq:operator}, \S\hyperref[sec:count]{\ref*{sec:energy}}\\
$T_m$ & $\max(1,D_0,\ldots,D_m)/D_m$ on exterior intervals & \S\ref{sec:relative}\\
\bottomrule
\end{tabular}
\end{center}

\begin{prop}\label{prop:three}
The following three estimates hold.
\begin{enumerate}
\item There are constants $b\in(0,1/4]$ and $H>0$ such that for $0<a\le b$ and $n\ge2$,
\begin{equation}\label{eq:rough}
 n\int_{I_a}L_n(t)\dd t\le H(1+a\log n).
\end{equation}
\item For every $0<\gamma<1/2$, on \eqref{eq:window},
\begin{equation}\label{eq:survive}
                  \av{|npP_n-1|}=o_\gamma(1).
\end{equation}
\item For each $1/2<c<1$,
\begin{equation}\label{eq:away}
            \frac n{\log n}\int_c^1 L_n(t)\dd t\longrightarrow0 .
\end{equation}
\end{enumerate}
\end{prop}
We prove the three parts in Sections~\ref{sec:stop}, \ref{sec:laplace} and \ref{sec:exterior}, respectively. First we show how they determine the coefficient.

\subsection{Logarithmic summation}
Since $nL_n=(1+t)^2 npP_n/h$ and $h\ge a$ on $I_a$, we have
\[
 \left|n\int_{I_a}L_n(t)\dd t-\frac94\log 2\right|
 \le 4\av{|npP_n-1|}+O(a).
\]
Take $0<\alpha<\beta<1$ and $\gamma<\min(\alpha,1-\beta)$.
Starting at $h=n^{-\beta}$, double the lower endpoint until the next interval would extend past $n^{-\alpha}$. The number of complete intervals is
$(\beta-\alpha)\log n/\log 2+O(1)$. The final part is bounded by one whole interval, by positivity. This proves \eqref{eq:logwindow}.

Apply the same argument with $(\alpha,\beta)=(\gamma,1-\gamma)$, using a smaller exponent in \eqref{eq:window} if necessary. Below $1/n$ the bound $L_n\le2$ gives normalized mass $O(1/\log n)$. From $1/n$ to $n^{-1+\gamma}$, \eqref{eq:rough} gives normalized mass $O(\gamma)+o(1)$, by summing the widths as a geometric series. For fixed $0<\epsilon<b$ the same bound from $n^{-\gamma}$ to $\epsilon$ is $O(\gamma+\epsilon)+o(1)$. The remaining interval is covered by \eqref{eq:away}. The constants in these two upper bounds are independent of $\gamma$ and $\epsilon$. Taking $n\to\infty$ first and then $\epsilon,\gamma\downarrow0$ gives total mass $9/4$. By \eqref{eq:away} and continuity of a test function at $1/2$, this proves \eqref{eq:basicweak}. In particular,
\begin{equation}\label{eq:totalband}
 \int_{1/2}^1 L_m(t)\dd t\lesssim \frac{\log(m+2)}{m+1}\qquad(m\ge0).
\end{equation}

\subsection{Two exact changes of scale}
For $0<s\le1/2$ we claim
\begin{equation}\label{eq:separate}
 L_{m+1}(s)=\tfrac12 L_m(4s)=2sL_m(1/(4s)).
\end{equation}
Fix a component $I$ of $C_m$. Each component of $4sC_m$ splits into two children in $4sC_{m+1}$, leaving a gap of length $2s\,4^{-m}\le 4^{-m}=|I|$. Adding $I$ to the children therefore fills the sum with their parent, including the endpoints. Thus $I+4sC_{m+1}=I+4sC_m$. Taking the union over $I$ gives $C_m+4sC_{m+1}=C_m+4sC_m$. Splitting the first coordinate of $C_{m+1}+sC_{m+1}$ now gives two translates of $\tfrac14(C_m+4sC_m)$ whose interiors are disjoint, since their hulls have length $1/4+s\le3/4$. This gives the first equality. Swapping the coordinates gives the second.

For a continuous $f$ on $[0,1]$, take $s=4^{-j}v$ on $[4^{-j-1},4^{-j}]$ with $j<n$. Use the first identity $j$ times. On $1/4\le v\le1/2$ use the second identity once and put $t=1/(4v)$. This gives
\begin{align}
 \int_0^1 f(s)L_n(s)\dd s
 &=\sum_{j=0}^{n-1}8^{-j}\int_{1/2}^1
 \left[f(4^{-j}t)L_{n-j}(t)
 +\frac{f(4^{-j}/(4t))}{8t^3}L_{n-j-1}(t)\right]\dd t
 \notag\\[-2pt]
 &\hspace{1cm}{}+O(4^{-n}\norm f_\infty).
 \label{eq:fold}
\end{align}
The remainder is the interval below $4^{-n}$. The two weights in brackets agree at $t=1/2$. After multiplication by $n/\log n$, \eqref{eq:basicweak} gives the limit $(9/2)8^{-j}f(s_j)$ for each fixed summand. For $j\le n/2$, \eqref{eq:totalband} bounds the normalized summands by $C8^{-j}\norm f_\infty$. The rest have sum $O(\norm f_\infty n8^{-n/2}/\log n)$ by the hull bound. This proves \eqref{eq:octant}, and completes the deduction of Corollary~\ref{cor:atoms}.

\subsection{The coefficient}
Reflection symmetry of $C_n$ about $1/2$ and interchange of the coordinates reduce the mean to four copies of $[0,\pi/4]$. With $s=\tan\theta$,
\begin{equation}\label{eq:angular}
 F_n=\frac4\pi\int_0^1 L_n(s)(1+s^2)^{-3/2}\dd s .
\end{equation}
One factor $(1+s^2)^{-1/2}$ comes from orthogonal projection and the other $(1+s^2)^{-1}$ from the angle differential. Testing \eqref{eq:octant} in \eqref{eq:angular} gives \eqref{eq:main}. The series is positive and convergent. Equivalence follows by division, and positivity of each $F_n$ absorbs the finitely many small indices into the two order constants. Section~\ref{sec:formal} gives the enclosure of $\K$.

As a check on the normalization, $L_0(s)=1+s$ and $L_1(s)=\min(1/2+2s,3/2)$ for $0\le s\le1$. The latter follows from \eqref{eq:separate} below $1/2$ and from the overlap of the two middle intervals above it. Integrating \eqref{eq:angular} gives
\[
 F_0=4/\pi,\qquad F_1=\frac4\pi\left(2+\frac{3}{2\sqrt2}-\sqrt5\right).
\]

\section{A localized law for the second moment}\label{sec:energy}

\subsection{The normalized count}\label{sec:count}
Work throughout on $1/2\le t\le1$. In the coordinate $(x+ty)/(1+t)$ the four similarities have the form $v\mapsto(v+d_j)/4$ with
\[
 (d_0,d_1,d_2,d_3)=(0,u,3-u,3),\qquad u=3z=1+2p.
\]
We treat this list as indexed, even at $t=1$ where the middle entries coincide.
A word $w$ of length $i$ gives a composition $F_w$ and an interval $I_w=F_w([0,1])$ of length $4^{-i}$. Put
\[
 Z_i(x)=\sum_{|w|=i}\ind_{I_w}(x),\qquad
 Q_i(g)=\int_0^1g Z_i^2\dd x,\qquad E_i=Q_i(1),\qquad D_i=\tfrac12(E_{i+1}-E_i).
\]
The dependence on $t$ is usually suppressed. We have $\int Z_i=1$, $P_i=|\{Z_i>0\}|$ and $E_0=1$.
Let $\mu_t$ be the image of the uniform infinite address law. It has no atoms, as is seen by conditioning on one coordinate. The measures $Z_i\dd x$ and $\mu_t$ can be coupled within distance $4^{-i}$ by taking the same prefix.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=10.65cm,y=.68cm,font=\small]
\foreach \x/\label in {0/0,.25/{1/4},.50/{1/2},.75/{3/4},1/1}{
 \draw[black!30,densely dotted] (\x,-2.58)--(\x,1.90);
 \node[above] at (\x,1.85) {$\label$};}
\foreach \x in {0,.25,.5,.75}{
 \draw[fill=ink!10,draw=ink] (\x,1.12) rectangle ++(.25,.50);}
\node[anchor=east] at (-.025,1.37) {$p=0$};
\foreach \x/\y in {0/0,.33/0,.42/-.58,.75/0}{
 \draw[draw=ink,fill=ink!16] (\x,\y) rectangle ++(.25,.44);}
\node[anchor=east] at (-.025,-.06) {$p>0$};
\begin{scope}[yshift=-.54cm]
\draw[->,black!60] (0,-1.41)--(1.035,-1.41);
\foreach \x in {.25,.67}{\draw[warm,fill=warm!20] (\x,-1.41) rectangle ++(.08,-.41);}
\draw[ink,fill=ink!28] (.42,-1.41) rectangle ++(.16,.41);
\node[below,warm] at (.29,-1.86) {$-1$};
\node[below,warm] at (.71,-1.86) {$-1$};
\node[above,ink,fill=white,inner sep=1.5pt] at (.50,-.95) {$+1$};
\node[anchor=east] at (-.025,-1.41) {$Z_1-Z_0$};
\end{scope}
\end{tikzpicture}
\caption{The first generation in a unit hull. The middle intervals in the second row are separated vertically to show their overlap. The overlap has length $p$ and each gap has length $p/2$ (illustrated for $p=4/25$).}\label{fig:change}
\end{figure}

Let $X_i$ denote the base-four number with $i$ independent digits, equally likely to be $0$ or $3$, and let $A_i,B_i$ be independent copies of $3+X_i-X'_i$ with $X'_i$ independent. Write $\varphi(y)=(1-|y|)_+$.
The pairs of words sharing their first letter contribute $E_i$ to $E_{i+1}$. Only the two middle children can overlap in positive length. In either order the intersection length of a pair is $4^{-i-1}$ times the tent function of its rescaled displacement. Summing over the $4^{2i}$ pairs in that order gives
\begin{equation}\label{eq:tent}
 D_i(t)=\tfrac14\E H_i(z),\qquad
 H_i(z)=4^i\varphi\big(4^i[A_i-(A_i+B_i)z]\big).
\end{equation}
In particular $D_i\ge0$, $D_0=p$ and $E_i=1+2\sum_{j<i}D_j$.

\begin{lem}\label{lem:local}
There is a nonnegative integrable $D$ on $[1/2,1]$ such that $D_i\to D$ almost everywhere and $\norm{D_i-D}_1\lesssim4^{-i/40}$.
For integers $i\ge r\ge16$ there is a nonnegative measurable $e_{i,r}$ with
\begin{equation}\label{eq:local}
 \begin{split}
 |Q_{i+1}(g)-Q_i(g)-2D(t)\mu_t(g)|&\le e_{i,r}(t),\\
 \int_{1/2}^1 e_{i,r}(t)\dd t&\lesssim(i+1)4^{-r/160}.
 \end{split}
\end{equation}
At almost every $t$ the first inequality holds simultaneously for all $|g|\le1$ with $\Lip(g)\le4^{i-r}$.
\end{lem}

\begin{proof}
We first prove a conditional estimate. Write $k=m+\ell$ with $m\ge\ell\ge1$. Reveal the first $m$ digits of all four coordinate strings in \eqref{eq:tent}, generating $\mc F_m$. For $d=\log_4(8/3)$ and $c_0=(3d-2)/2$ we claim
\begin{equation}\label{eq:freeze}
 \int_{1/2}^1\E\left|\E(H_{k+1}-H_k\mid\mc F_m)\right|\dd t
 \lesssim 4^{\ell-m}+4^{-c_0\ell}.
\end{equation}
The $z$ and $t$ differentials are comparable. Put $T=4^\ell$, $\delta=4^{-m}$, fix the two prefixes $A_m=A$, $B_m=B$ and set $z_0=A/(A+B)$, $v=(A-(A+B)z)/\delta$. Apart from $\delta^{-1}$ the conditional kernel is
\[
 \E K_T(v+(1-z)V-zW),\qquad K_T(y)=T\varphi(Ty),
\]
where $V,W$ are independent length-$\ell$ differences. Freezing $z$ at $z_0$ inside the tail changes the argument from $(1+O(\delta))v+c$ to $v+c$, with $|c|\le1$. The support is bounded in $v$ and $\norm{K_T'}_1=2T$, so the integrated error is $O(\delta T)$, also at the next depth. The Jacobian cancels $\delta^{-1}$.

Use the Fourier convention $\widehat f(\xi)=\int f(x)\ee^{-2\pi i x\xi}\dd x$. Let $f_\ell$ be the transform of the difference law. Each digit of a difference has probabilities $1/4,1/2,1/4$ and the sum of squares of the prefix weights at depth $b$ is $(3/8)^b$. We use
\begin{align}
 \Prb(z_0\in J)&\lesssim (|J|+4^{-m})^d,
 \label{eq:frost}\\
 \sum_{\substack{j\in\mathbb Z\\|j|\le CR}}\sup_{\xi\in[j,j+1]}|f_\ell(\xi)|^2
 &\lesssim_C R\min(R,T)^{-d}\qquad(R\ge1).
 \label{eq:spectrum}
\end{align}
For \eqref{eq:frost} choose $4^{-b}\asymp\max(|J|,4^{-m})$ for an interval $J$ of length at most one. The ratio condition puts the two prefixes in a strip of width $O(4^{-b})$ about a line of slope comparable to one. At depth $b$ each coordinate has spacing at least $3\cdot4^{-b}$. For fixed first prefix $A$ the strip therefore meets at most $M=O(1)$ second prefixes $B$, and conversely. If $\mathcal P$ denotes the allowed pairs and $w$ their marginal prefix weights, then
\[
 \sum_{(A,B)\in\mathcal P}w(A)w(B)
 \le\tfrac12\sum_{(A,B)\in\mathcal P}(w(A)^2+w(B)^2)
 \le M(3/8)^b\lesssim (|J|+4^{-m})^d .
\] For \eqref{eq:spectrum} take $4^b\asymp\min(R,T)$ with $b\le\ell$. By orthogonality, $f_b$ has squared integral $4^b(3/8)^b$ over a period $4^b$ and its derivative satisfies the same upper bound up to a constant. The remaining factor in $f_\ell$ has bounded magnitude and derivative. Use the one-dimensional $H^1$ bound on each unit interval and sum over periods.

The square of the Fourier transform of the frozen difference is bounded by
\[
 C |f_\ell((1-z_0)\xi) f_\ell(z_0\xi)|^2
       \min\{(|\xi|/T)^4,(T/|\xi|)^4\}.
\]
This follows from the squared sinc transform of $K_T$ and the quadratic error in the next symmetric digit at zero. On $R\le|\xi|\le2R$, partition the two arguments into unit intervals. Each pair restricts $\xi$ to length at most two and $z_0$ to length $O(1/R)$. Equations \eqref{eq:frost} and \eqref{eq:spectrum} bound the integrated product before the minimum by $CR^2\min(R,T)^{-3d}$. Summing dyadically with the minimum gives $O(T^{2-3d})$, including the frequencies below one. Plancherel and Cauchy--Schwarz on bounded spatial support and then in the prefixes prove \eqref{eq:freeze}.

Take $\ell=\lfloor k/(2+c_0)\rfloor$. Since $c_0/(2+c_0)>1/40$, the $L^1$ norms of successive differences are summable with the stated decay. This gives the limit, almost everywhere convergence and $\int E_i\dd t\lesssim i+1$.

For localization take $s=\lfloor r/2\rfloor$, $\ell=\lfloor r/8\rfloor$. Group the ordered pairs at both depths that agree for $i-s$ letters. Replacing $g$ on each such parent by its mean for the copy of $\mu_t$ incurs error at most $4^{s-r}(E_s+E_{s+1})$. Their frozen difference is $2D_s\mu_t(g)$. In each other group let $j<i-s$ be the common prefix length and $k=i-j-1$. Use the value of $g$ at the first word's left endpoint through level $i-\ell$, the same choice for the two depths. The total replacement error is bounded by $4^{\ell-r}(E_i+E_{i+1})$. For each $j$ the two orders of the split contribute at most half the conditional absolute moment in \eqref{eq:freeze} with $m=k-\ell$. Indeed $r\ge16$ gives $\ell\ge1$ and $k\ge s$ gives $m\ge s-\ell\ge\ell$. The first error in \eqref{eq:freeze} is $4^{\ell-m}=4^{2\ell-k}\le4^{2\ell-s}$. This bound is independent of $g$, even if the test depends on $t$. Adding these majorants and $2|D_s-D|$ gives an integral bounded by
\[
 C\left((s+1)4^{s-r}+4^{-s/40}
 +(i+1)(4^{\ell-r}+4^{2\ell-s}+4^{-c_0\ell})\right).
\]
As $c_0/8>1/160$, this proves \eqref{eq:local}.
\end{proof}

\section{A stopping estimate and its two uses}\label{sec:stop}

\begin{lem}\label{lem:stop}
Given $\kappa\ge2$, put $r=\lceil160(\kappa+4)\log_4(n+2)\rceil$. Outside a set of slopes of measure $O_\kappa(n^{-\kappa})$, whenever $0<D(t)<\infty$,
\begin{equation}\label{eq:stop}
            nP_n(t)\lesssim 1+E_{r+1}(t)/D(t).
\end{equation}
\end{lem}

\begin{proof}
For a threshold $V\ge1$, stop in the base-four partition of $[0,1]$ at the first cell $I$ with $\mu_t(I)>V|I|$. These cells have total length at most $1/V$. Up to depth $j$ let $g_j$ be the minimum of $1$ and the functions
$(\dist(x,I)/|I|-1)_+$ for the cells already stopped. Then $g_0=1$, $g_j$ decreases and $\Lip(g_j)\le4^j$. If $g_j(x)>0$, any level-$j$ cell within $4^{-j}$ of $x$ is nonheavy, since otherwise its first stopped ancestor would force $g_j(x)=0$.

A word interval of depth $m$ coming within $2|I|$ of a stopped cell of depth at most $m$ lies in its $3|I|$-neighborhood, of length $|I|+2\cdot3|I|=7|I|$ before restriction to the unit hull. The union of these neighborhoods has length at most $7/V$. On each remaining word interval $g_m=1$, so their number times $4^{-m}$ is at most $\mu_t(g_m)$. The next $m$ levels within each interval cover a fraction $P_m$. Hence
\begin{equation}\label{eq:rec}
 P_{2m}\le7/V+P_m\mu_t(g_m).
\end{equation}

For $M$ words of depth $j$, the squared $L^2$ norm of the sum of their descendant counts $l$ levels later is at most $M^2 4^{-j}E_l$, by the triangle inequality. We use this estimate twice.
For a cell $I$ stopped at level $j$, write $\delta=4^{-j}$. Words meeting the region where $g_{j-1}>0$ within $2\delta$ of $I$ lie in an interval of length $7\delta$. They are covered by at most four level-$(j-1)$ cells of length $4\delta$ meeting these words, all nonheavy. The mixture mass of the words is at most $16V\delta$, so their number is at most $16V$. Summing the squared norm bounds over stopped cells gives
\[
 \sum_{j=1}^m Q_{r+j}(g_{j-1}-g_j)\le256VE_r .
\]
For a level-$m$ cell meeting $\{g_m>0\}$, all words crossing its interior lie in that cell and its two neighbors. Their number is at most $3V$. Summing these numbers over the cells counts each word at most twice, up to endpoints. Thus $Q_{r+m+1}(g_m)\le6VE_{r+1}$.

Use \eqref{eq:local} at $i=r+j$ with test $g_j$ and sum. For $m\le n$ this gives
\begin{align*}
 2(m+1)D\mu_t(g_m)
 &\le Q_{r+m+1}(g_m)-Q_r(1)+\sum_{j=1}^m Q_{r+j}(g_{j-1}-g_j)
                 +\sum_{j=0}^n e_{r+j,r}(t)\\
 &\le 300VE_{r+1}+\sum_{j=0}^n e_{r+j,r}(t).
\end{align*}
The sum of errors exceeds one on a set of measure $O_\kappa(n^{-\kappa})$, common to all thresholds. Elsewhere put $H=E_{r+1}/D$. For $m\ge1024H$ take $V=m/(1024H)$ to get $\mu_t(g_m)\le301/2048<1/4$. Thus
$P_{2m}\le P_m/4+7168H/m$, also true for smaller $m$ by $P_{2m}\le1$. Multiply by $2m$, iterate at powers of two and use nesting at the last power of two below $n$.
\end{proof}

\subsection{Uniform control near the interval projection}
For $u=3z$ put
\begin{equation}\label{eq:operator}
 \dif_u f(x)=\tfrac14\sum_{i,j=-1}^{1}(2-|i|)(2-|j|)
 f(4x+iu+j(3-u)).
\end{equation}
Expanding the difference digits in \eqref{eq:tent} gives $4D_k=\dif_u^k\varphi(3-2u)$. At $u=1$ the integer shifts have weights $4-|j|$, $|j|\le3$, before division by four. Linear interpolation gives $\dif_1\varphi=\varphi$. For $|x|\ge3/4$ only an extreme shift can contribute and its value is independent of $u$. Elsewhere $\varphi\ge1/4$ and the Lipschitz bound on the shifted tents gives
\[
 (1-24p)\varphi\le \dif_u\varphi\le(1+24p)\varphi .
\]
In particular for small $a$ and $t\in I_a$, $|\log(D_k/p)|\le Cak$ for all finite $k$.

Let $\|\cdot\|_{q,a}$ denote the norm for the probability measure $\dd t/a$ on $I_a$. With $D_\infty=D$, for each fixed $1\le q<\infty$ we have, for all sufficiently small $a$,
\begin{equation}\label{eq:near}
 \left\|\sup_{0\le k\le\infty}
    \left(\left|D_k/p-1\right|+\left|p/D_k-1\right|\right)\right\|_{q,a}
 \lesssim_q a\log(1/a).
\end{equation}
Indeed, if $Y=\sup_{k\le\infty}|\log(D_k/p)|>2Cam$ for $m\ge1$ (with $Y=\infty$ if $D=0$), the variation after $m$ is at least $c a\ee^{-Cam}\min(1,am)$. By Lemma~\ref{lem:local},
\[
 \Prb_a(Y>2Cam)\lesssim
 \frac{4^{-m/40}\ee^{Cam}}{a^2\min(1,am)}
 \lesssim a^{-3}\ee^{-c' m}.
\]
In particular $D>0$ almost everywhere on this interval. Take $m_0=\lceil C_q\log(1/a)\rceil$. On $Y\le 2Cam_0$ the desired bound holds pointwise. On the complement sum the last probability bound against $\exp(2Cqa(m+1))$ for $m\ge m_0$, choosing $C_q$ sufficiently large. This proves \eqref{eq:near}.

Using $E_{r+1}=1+2\sum_{k\le r}D_k$ and H\"older's inequality in \eqref{eq:near}, we get
$\norm{E_{r+1}/D}_{q,a}\lesssim_q a^{-1}+r+1$ for $q=1,2$. Integrating \eqref{eq:stop} with $\kappa=2$ and using $L_n\le2$ on the exceptional set proves \eqref{eq:rough}. For each fixed $\delta>0$ we will also use
\begin{equation}\label{eq:square}
 \sup_{\delta n\le m\le n}\norm{np P_m}_{2,a}\lesssim_\delta 1
 \quad\text{on \eqref{eq:window}, for large $n$.}
\end{equation}
Take $\kappa=5$ at depth $m$. Off the exceptional set use $a\log n=o(1)$, and on it bound the squared norm contribution by $O_\delta((na)^2 n^{-5}/a)$.

\subsection{The requirement away from the interval projection}
The following is the computer-assisted part of the argument. Its verification is given in Section~\ref{sec:cert}.
\begin{prop}[Compact slope intervals]\label{prop:compact}
For each $1/2<c<1$, there are $B_c>0$ and a nonnegative $W_c\in L^1([c,1])$ such that for almost every $t$ in this interval and all integers $0\le j\le k$,
\begin{equation}\label{eq:compact}
              D_k(t)>0,\qquad E_j(t)/D_k(t)\le B_c(1+j+W_c(t)).
\end{equation}
\end{prop}
Letting $k\to\infty$ first with $j=0$ gives $D>0$ almost everywhere there. Then \eqref{eq:compact} holds also with $D$ in the denominator. Applying \eqref{eq:stop} with $\kappa=2$ shows that
\begin{equation}\label{eq:ui}
 \{\,nP_n/\log n:n\ge2\,\}\quad\text{is uniformly integrable on }[c,1].
\end{equation}
Indeed, outside the exceptional sets the functions are bounded by a constant times $1+W_c$. The restrictions to the exceptional sets tend to zero in $L^1$. To deduce \eqref{eq:away} we will still have to prove convergence to zero in measure.

\section{Signed changes and three projected words}\label{sec:triple}

Write $\E_a$ for averaging over $I_a$ and over $x\in[0,1]$. Define $\Delta_i=Z_{i+1}-Z_i$. The change within a word, expressed in its own coordinate, is the function
\begin{equation}\label{eq:pulse}
 f(v,p)=\ind_{(1/2-p/2,\,1/2+p/2)}(v)
 -\ind_{(1/4,\,1/4+p/2)\,\cup\,(3/4-p/2,\,3/4)}(v).
\end{equation}
Endpoint conventions are immaterial. Summing $f$ over the level-$i$ words gives $\Delta_i$. Summing $|f|$ gives a count $J_i$. In particular $\int f=0$, $\int |f|=2p$ and $|\Delta_i|\le J_i$.

\begin{prop}\label{prop:changes}
For sufficiently small $a$ and every finite real sequence $(b_i)$,
\begin{equation}\label{eq:cov}
 \left|\E_a\left(\sum_i b_i\Delta_i\right)^2-
        2\av p\sum_i b_i^2\right|\lesssim a^2\sum_i b_i^2 .
\end{equation}
For every fixed $0<\gamma<1/2$, uniformly on \eqref{eq:window} for large $n$,
\begin{equation}\label{eq:third}
 \E_a|\Delta_i|^3\lesssim_\gamma a+i a^3\qquad(0\le i\le n).
\end{equation}
\end{prop}

\subsection{Pair estimates}
We give the cancellation argument for \eqref{eq:cov}. Changing variables to $p$ replaces the shell average by integration on a subinterval of $[b,2b]$, $b\asymp a$, against $g(p)\dd p/b$ with $|g|+b|g'|\lesssim1$. The endpoints of this subinterval will matter.
For $d\ge0$, grouping pairs of words by their first different letter gives
\[
 \int\Delta_i\Delta_{i+d}\dd x=\mathcal B_d+\tfrac12\sum_{\ell<i}
 \int_0^{4p}\Delta_\ell(y)\Delta_{\ell+d}(4p-y)\dd y,
\]
where $\mathcal B_0=2p$ and $\mathcal B_d=\frac12\int_0^{4p}\Delta_{d-1}(y)\dd y$ for $d>0$. Indeed a common prefix cancels against its spatial scale when summed. At a divergence the two middle children give the two reflected coordinates $y,4p-y$ with Jacobian $1/4$ in each order. In the ancestor term for $d>0$, only the positive interval in \eqref{eq:pulse} has two surviving children.

A word of scale $s=4^{-\ell}$ has left endpoint $b_v+e_vp$, with $b_v$ running over a regular mesh of spacing $s$ and $|e_v|\le2/3$. To have a change meeting $[0,4p]$ we need $s\le32b$ and there are $O(b/s)$ eligible words in the entire shell. At fixed $p$ there are $O(\sqrt{b/s})$ starts in any interval of length $O(s)$ within $[-Cb,Cb]$. In fact $X_\ell,Y_\ell$ in the projection must both be $O(b)$. The initial zeros leave $O(\sqrt{b/s})$ choices of $Y_\ell$ and each allows boundedly many $X_\ell$. Whole-word integrals of $f$ vanish, so only words cut by $4p$ contribute to $\mathcal B_d$ for $d>0$. This bounds $|\mathcal B_d|$ by $Cb^2\sqrt{s/b}$ when $s=4^{1-d}\le32b$, and by zero otherwise.

For a divergent pair of scales $s$ and $s'=4^{-d}s$, parametrize each of the three intervals of \eqref{eq:pulse} by $c+pr$, where $(c,r)$ ranges over
\[
 (1/4,[0,1/2]),\quad (1/2,[-1/2,1/2]),\quad (3/4,[-1/2,0])
\]
with signs $-,+,-$. Using primed variables for the second word gives
\[
 B=4-e_v-e_{v'}-sr-s'r',\quad
 p_*=(b_v+b_{v'}+sc+s'c')/B,\qquad
 |\dd p\dd y|=\frac{ss'p_*^2}{B}\dd r\dd r'.
\]
Here $B\ge5/3$. Delete $s'c'$ and $s'r'$ from the fraction and the corresponding Jacobian and weight, including the interval test. The frozen expression integrates to zero in the second signed variable. Restoring these terms moves $p_*$ by $O(s')$. When both parameter values are inside, the normalized sum of errors over all pairs is
$O(b^{-1}(b/s)(b/s')ss' b s')=O(b^2s')$.
When the interval test changes, the frozen parameter lies within $O(s')$ of an endpoint. For each first word and first residual the fixed-parameter count at that endpoint leaves $O(\sqrt{b/s'})$ second words. The resulting error is $O(b^3\sqrt{s'/b})$, which absorbs the interior error. Summing over $\ell$ gives $O(b^3 2^{-d})$ uniformly in $i$. Together with the ancestor sum $O(b^2)$ and $2|b_i b_{i+d}|\le b_i^2+b_{i+d}^2$, this proves \eqref{eq:cov}.

For two distinct changes at the same depth the unsigned Jacobian bound and the eligible word counts give $O(b^3)$ per divergence level. Thus
\begin{equation}\label{eq:two}
 \E_a J_i\lesssim a,\qquad \E_a[J_i(J_i-1)]\lesssim i a^3.
\end{equation}
These bounds apply also on fixed enlargements where $p\asymp a$.

\subsection{Coordinates for three different words}\label{sec:coords}
At the first split of two words, the only children that can overlap in positive length are the two middle ones. Their coordinate digits are $(0,3)$ and $(3,0)$. Thus both coordinates first differ at the same digit and in opposite orders. Reflect the second coordinate. Now the orders agree. Remove the common prefix of the three words and write the remaining length as $k+1+s$, with $k\ge1$ the distance between the two splits and $s$ the length after the second split. There are $3\cdot2\cdot2=12$ choices, from the close pair among three labels, its order and the side of the first split. By permutation and reflection, in each coordinate the left endpoints have the form
\[
 \tfrac14(P+4^{-k}U),\qquad \tfrac14(P+4^{-k}(3+V)),\qquad
 \tfrac14(3+W),
\]
where $P,U,V,W$ are independent Cantor strings of lengths $k-1,s,s,k+s$. The two coordinates are independent copies, labeled $x,y$. All tests used here are invariant under reflection of their residual. Put
\begin{align*}
 q&=4^{-s},\quad \delta=4^{-k-1}q,\quad
 A=3+V-U,\quad B=3+W-P-4^{-k}U,\\
 S&=B_x+B_y,\quad z_0=B_x/S,\quad
 H=(A_xB_y-A_yB_x)/S,\quad r=(A_x+A_y)/S,\quad \alpha=4^{-k}r.
\end{align*}
We have $2\le A,B\le4$ and $0<\alpha\le1/2$. For the projected starts $a_j$ write $v_j=(x-a_j)/\delta$ in parent coordinates. Subtracting the starts gives
\begin{equation}\label{eq:coordinates}
 z=z_0+4^{-k}q(v_3-v_1)/S,\qquad
 v_2=(1-\alpha)v_1+\alpha v_3-H/q .
\end{equation}
The absolute Jacobian is $\delta4^{-k}q/S$. For each order, the number of triples in a parent is $4^{3(k+1+s)}4^{-k}/256$, by counting the four free strings in each coordinate. The number of parents cancels the scale of a parent. Thus for tests supported in $[0,1]$ the contribution for this pattern, including an angular weight $w(z)$, equals
\begin{equation}\label{eq:chart}
 \frac1{16q}\E\int_{[0,1]^2}\frac{w(z)}S
          \prod_{j=1}^3 f_j(v_j,p(z))\dd v_1\dd v_3 .
\end{equation}

Freeze $P$ and the first $m\le s$ digits of $U,V,W$ in both coordinates. Use a star for the resulting truncations, and let $d=4^{-m}$. Differentiating $H=A_x-z_0(A_x+A_y)$ gives
\begin{equation}\label{eq:linear}
 H=H_*+dY+O(d^2),\quad
 Y=\sum_{j=1}^3 c_j((1-z_*)\xi_j^x-z_*\xi_j^y),\quad
 (c_j)=(1,-(1-\alpha_*),-r_*).
\end{equation}
The tails $\xi_j$ in order $V,U,W$ have lengths $s-m,s-m,k+s-m$. The coefficients have absolute values in $[1/2,2]$ and all second derivatives are uniformly bounded, since $S\ge4$. This also applies when the tails are continued indefinitely.

\subsection{A cubic Fourier estimate}
Let $\mu_{z,b}$ be the law of $(1-z)X_b+zY_b$ for two independent strings, and allow $b=\infty$. For $\eta=1/16$, $\sigma=1/32$ define
\[
 g_b(z)=\int_{|\xi|\le 8\cdot4^{(1+\sigma)b}}
 (1+|\xi|)^\eta|\widehat\mu_{z,b}(\xi)|^3\dd\xi
\]
with no cutoff if $b=\infty$. Then
\begin{equation}\label{eq:fourier}
                  \int_{1/4}^{3/4}g_b(z)\dd z\lesssim1 .
\end{equation}
Indeed the modulus for one string is $\prod_{\ell=1}^b|\cos(3\pi\xi/4^\ell)|$. On $4^j\le|\xi|\le4^{j+1}$ retain $l=\min(j,b)$ factors. Over full periods the means of the second and fourth powers are $2^{-l}$ and $(3/8)^l$, because the largest nonzero frequency dominates the lower ones. Change variables to $((1-z)\xi,z\xi)$ with Jacobian $|\xi|$ and interpolate the two powers by Cauchy--Schwarz. The unweighted integral on the band is $O(4^j(3/16)^l)$. This sums with the weight since $4^{\eta+(1+\eta)\sigma}(3/4)<1$. The same bound at fixed $z$, with right side $Cg_b(z)$ instead of a constant, controls the weighted Fourier integral of the law of $Y$ up to $4^{(1+\sigma)b}$ when all three lengths are at least $b$. Discard extra factors, apply H\"older with exponents $3,3,3$ and rescale each frequency separately.

\subsection{Cancellation in the third moment}
We finish the proof of \eqref{eq:third}. The order of the parameter choices is useful. The extra frequency range $T^\sigma$ in \eqref{eq:fourier} allows smoothing on scale $T^{-\sigma/2}=T^{-1/64}$, while $\eta=1/16$ gives a stronger gain from cancellation. Taking $N=160$ integrations by parts makes the remaining high frequencies negligible. We allow a loss $4^{2\epsilon m}$ with $\epsilon=1/4096$ in counting prefixes. The resulting decay $4^{-s/512}$ explains the cutoff at $8192\log_4 n$, where this gain reaches $n^{-16}$.

\noindent Majorize $|\Delta_i|^3$ by $J_i\Delta_i^2$. In the latter integral enlarge the angular density to a smooth nonnegative $w_a(z)$ supported where $p\asymp a$, with $\norm{w_a^{(l)}}_\infty\lesssim_l a^{-1-l}$. Expand with tests $|f|,f,f$. Repeated words cost $O(a+i a^3)$ by \eqref{eq:two}.

After a split the two residuals are within $4p$ of opposite endpoints. While the distance is below $1/4$, only an extreme child occurs and this distance multiplies by four. Thus on any path through a fixed point, consecutive branchings must be at least $\lfloor\log_4(1/(Ca))\rfloor$ levels apart. Each branching can at most double the number of continuations. For a sufficiently large constant $C$ and small $a$,
\begin{equation}\label{eq:branch}
 \norm{Z_m}_\infty\le 2^{1+m/\lfloor\log_4(1/(Ca))\rfloor}
\end{equation}
up to null endpoints. Set $s_0=\lceil8192\log_4 n\rceil$. At $s<s_0$ two words share their first $(i-s_0)_+$ letters. Given one of this pair and the third word, \eqref{eq:branch} leaves $O_\gamma(1)$ choices at the point in question. Thus these triples cost $O_\gamma(i a^3)$ by \eqref{eq:two}.

For $s\ge s_0$ put $m=\lfloor3s/4\rfloor$, $b=s-m$, $T=4^b$ and $d=4^{-m}$. Then $q=d/T$, $d\le64T^{-3}$ and $d=o(a)$. By \eqref{eq:coordinates} only prefixes with $|H_*|\le Cd$ and $\dist(z_*,\supp w_a)\le Cd$ contribute. Call these prefixes active. For every nonnegative $g$ and $\epsilon>0$, for sufficiently large $n$,
\begin{equation}\label{eq:spread}
 d^{-1}\E\left[\ind_{\rm active}\frac1{2d}
    \int_{z_*-d}^{z_*+d}g(z)\dd z\right]
       \lesssim_\epsilon 4^{2\epsilon m}\int_{1/4}^{3/4}g(z)\dd z .
\end{equation}
In fact at each such $z$ both $|(1-z)A_{x,*}-zA_{y,*}|$ and the analogous expression with $B$ are $O(d)$. Condition on $P$ and the two truncations of $U$. These restrictions then involve independent pairs $V_*$ and $W_*$. Each has probability at most $Cd\norm{Z_m}_\infty$ by reflection and integration of the count over a length-$O(d)$ interval. Apply \eqref{eq:branch} and integrate first in the prefixes.

In \eqref{eq:chart} freeze $w_a/S$, $\alpha$ and the pulse parameters. Replace $H/q$ by $H_*/q+TY$. The weight changes by $O(a^{-2}d)$ and the area of pulse discrepancies is $O(dT)$ since $1-\alpha_*\ge1/2$ and $d^2/q=dT$. By \eqref{eq:spread} with $g=1$, the error per pattern is $O(a^{-2}4^{2\epsilon m}dT^2)$.
For the conditional law $\lambda_*$ of $Y$ put $R=T^{1+\sigma}$ and
$B_*=\int_{|\xi|\le R}(1+|\xi|)^\eta|\widehat\lambda_*(\xi)|\dd\xi$.
Changing the angle in $Y$ to any $z$ within $d$ of $z_*$ costs at most $Cd|\xi|$ in the transform by coupling. Thus $B_*\le Cg_b(z)+CdR^{2+\eta}$. The last term is bounded. By \eqref{eq:spread} and \eqref{eq:fourier},
\[
 d^{-1}\E[\ind_{\rm active}(1+B_*)]\lesssim_\epsilon4^{2\epsilon m}.
\]

It remains to estimate the frozen residual integral with its factor $T$. Smooth the second test at width $\tau=T^{-1/64}$ with a compactly supported smooth unit mollifier. The discrepancy is bounded by a fixed number of smooth bumps of width $O(\tau)$ near its endpoints. For any of these smooth tests $F$ and $v=(1-\alpha_*)v_1+\alpha_*v_3-H_*/q$, inversion gives
\[
 T\E[F(v-TY)\mid\text{prefixes}]=
 \int\ee^{2\pi i\xi v/T}\widehat F(\xi/T)\widehat\lambda_*(\xi)\dd\xi .
\]
Below $R$ the error bumps cost $O(\tau B_*)$. In the main term, after integrating in $v_1,v_3$, the multiplier apart from the constant phase and the law vanishes at zero because the two signed tests have integral zero. Bounded first moments give the bound $C\min(1,|\xi|/T)$, hence cost $O(T^{-\eta} B_*)$. Above $R$ rapid decay bounds each integral by $C_N(T/\tau)(\tau R/T)^{1-N}=O(T^{-1})$ with $N=160$. In particular this argument only needs the finite Fourier estimate up to its cutoff.

Including the frozen weight, the absolute integrated contribution per pattern is at most
\[
 C a^{-2}4^{2\epsilon m}(dT^2+T^{-1/64})\lesssim a^{-2}4^{-s/512}
 \qquad(\epsilon=1/4096).
\]
There are at most $12(i+1)^2$ patterns. Since $a\ge n^{-1}$, the part with $s\ge s_0$ is $O(n^{-12})$. This proves \eqref{eq:third} and Proposition~\ref{prop:changes}.

\section{From the Laplace transform to projection length}\label{sec:laplace}

Throughout this section assume \eqref{eq:window}. Define
\[
 G_j(\lambda)=\int_0^1(1-\ee^{-\lambda Z_j(x)})\dd x .
\]
For intuition, suppose that a fraction $1/(mp)$ of the hull survives and that on this fraction $Z_m/(mp)$ has approximately the exponential law of mean one. This predicts $mp\,G_m(A/(mp))\approx1-(1+A)^{-1}$. The analogy is with Yaglom's law for a critical branching process conditioned on survival. See Athreya and Ney \cite[Ch.~I]{AN} for the classical theory and Pek\"oz and R\"ollin \cite{PR} for a quantitative version. Here the projected words overlap deterministically, so the variance estimate below must supply the evolution of the transform.

Over $l$ levels the leading change is $-\lambda^2lp\,G_k'(\lambda)$. This is the first-order change from evaluating $G_k$ at $\lambda/(1+lp\lambda)$ instead of $\lambda$. The reciprocal parameter then increases by $lp$ at every backward step. We justify this computation first and return to the conditional law after recovering the support.
\begin{prop}\label{prop:laplace}
For fixed $A>0$ and $0<\delta<1$, uniformly in integers $\delta n\le m\le n$,
\begin{equation}\label{eq:laplace}
   \av{\left|mp\,G_m(A/(mp))-\frac{A}{1+A}\right|}=o(1).
\end{equation}
\end{prop}

\begin{proof}
Partition the first $m$ steps into blocks of length $L=\lceil(\log n)^2\rceil$ and one possible shorter block. For a block from $k$ to $k+l$ let $X=Z_k$, $Y=Z_{k+l}$ and $U=Y-X$. Proposition~\ref{prop:changes} implies
\begin{equation}\label{eq:blockmom}
 \E_a U^2=2l\av p+O(la^2),\quad
 \E_a X^2\lesssim1+na,\quad
 \frac1{(na)^2}\sum_{\rm blocks}\E_a|U|^3
 \lesssim_\gamma L^2\big((na)^{-1}+a\big)=o(1).
\end{equation}
The last inequality uses $|\sum_{i=1}^l x_i|^3\le l^2\sum |x_i|^3$. In particular, for each fixed $\epsilon>0$,
\begin{equation}\label{eq:jumps}
       \sum_{\rm blocks}\E_a[U^2\ind_{\{|U|>\epsilon na\}}]=o(na).
\end{equation}

\smallskip
\noindent\emph{Variance with a delayed weight.}
Put $r=2\lceil2000\log_4(n+2)\rceil$. For full blocks with $k\ge L>r$ write $X_0=Z_{k-r}$. By \eqref{eq:cov}, $\E_a(X-X_0)^2\lesssim ar$. For any measurable parameter $n^{-4}\le\lambda(t)\le C/(na)$, we have the uniform estimate
\begin{equation}\label{eq:delayed}
 \av{\left|\int\ee^{-\lambda X_0}U^2\dd x
               -2Lp\int X\ee^{-\lambda X}\dd x\right|}=o(La).
\end{equation}
Let $W$ be the set of endpoints at level $k-r$, and put
$\chi=\min(1,4^{k-r/2}\dist(x,W))$ and $g=\chi\ee^{-\lambda X_0}$.
Then $|\{\chi<1\}|\le4\cdot4^{-r/2}$. The Lipschitz constants of $g$ and $gX_0$ are bounded by $4^{k-r/2}$ and $n^4 4^{k-r/2}$, respectively, since both functions vanish at the walls and $y\ee^{-\lambda y}\le1/\lambda$.

Sum \eqref{eq:local} with delay $r/2$ over the block. The mean error is $O(nL4^{-r/320}/a)=o(La)$. Also $\av{|D-p|}=o(a)$ by \eqref{eq:near}. Coupling at the common prefix of length $k$ gives
\[
 \left|\mu_t(g)-\int gX\dd x\right|\le4^{-r/2},
 \qquad \left|\int gX_0U\dd x\right|\le n^4 4^{-r/2}.
\]
For the second inequality it is important to keep the word labels. Put $H=gX_0$ and let $a_w$ be the left endpoint of $I_w$. With $\widetilde Z_l$ the depth-$l$ count in a unit hull, the identity $\int_0^1(\widetilde Z_l-1)=0$ gives
\[
 \int HU\dd x
 =4^{-k}\sum_{|w|=k}\int_0^1
 [H(F_w(v))-H(a_w)](\widetilde Z_l(v)-1)\dd v .
\]
Each of the two probability measures in the difference averages $H$ over the same interval of length $4^{-k}$. Their averages differ by at most $4^{-k}\Lip(H)$. The $4^k$ terms cancel the outside factor. This cancellation holds for the descendants of each labelled word. Integrating the full change $U$ over a single word interval can also count descendants from overlapping words. For example take $k=l=1$, $t=7/11$ and hence $p=1/12$. In the right middle interval the left middle neighbour contributes on the final fraction $4p=1/3$ of its own hull. By symmetry and \eqref{eq:pulse}, the integral of $U$ over the right middle interval is
\[
          \tfrac14\int_0^{1/3} f(v,1/12)\dd v
          =-\tfrac14\cdot\tfrac1{24}=-\tfrac1{96}.
\]

The remaining cross term costs $\E_a|(X-X_0)U|\lesssim a\sqrt{rL}=o(La)$. Hence the identity $U^2=Y^2-X^2-2XU$ gives
$\int gU^2=2Lp\int gX+o(La)$ in shell $L^1$. On the right the weight $g$ can be replaced by $\ee^{-\lambda X}$, since
\[
 \E_a[X|g-\ee^{-\lambda X}|]
 \lesssim\sqrt{1+na}\left(2^{-r/2}+(na)^{-1}\sqrt{ar}\right)=o(1).
\]
To remove $\chi$ on the left, use this very estimate at $\lambda=n^{-4}$. Since $\int X=1$ and $1-\int X\ee^{-n^{-4}X}\le n^{-4} E_k$, \eqref{eq:blockmom} yields
\[
 0\le\E_a[(1-\chi)U^2]\le \E_a[(1-\chi\ee^{-n^{-4}X_0})U^2]=o(La).
\]
This proves \eqref{eq:delayed}.

\smallskip
\noindent\emph{Changing the parameter along the blocks.}
For each block choose a parameter $\lambda=\lambda_k(t)\asymp(na)^{-1}$. We show
\begin{equation}\label{eq:tel}
 \sum_{\rm blocks}
 \av{\left|G_{k+l}(\lambda)-G_k(\lambda)+
      \lambda^2lp\,G'_k(\lambda)\right|}=o((na)^{-1}).
\end{equation}
Write $\Lambda=C/(na)$ for a common upper bound.
For $k\ge L$ the linear term in Taylor's formula is bounded in shell mean by
\[
 \Lambda\av{\left|\int\ee^{-\lambda X}U\dd x\right|}
 \lesssim\Lambda\left(\Lambda a\sqrt{rL}
      +4^{-r/2}+2^{-r/2}\sqrt{La}\right).
\]
Indeed replace $X$ by $X_0$, insert the cutoff and use the prefix coupling on $g$. This estimate also applies to a final short block. Its sum is $o((na)^{-1})$. The first block has vanishing linear term as $X=1$. For the first and final short blocks the second-order costs are $O(\Lambda^2La)$ each. On all other blocks the sum of third-order remainders is bounded by $C\Lambda^3\sum\E_a|U|^3=o((na)^{-1})$, using the nonnegative segment between $X$ and $Y$.

For the quadratic terms replace $\ee^{-\lambda X}$ by $\ee^{-\lambda X_0}$. Before multiplication by $\Lambda^2$ the part $|U|>na$ costs $o(na)$ by \eqref{eq:jumps}. Where $|X-X_0|\le\epsilon na$ the cost is $O(\epsilon na)$ after summing. On the remaining part with $|U|\le na$ the cost per block is at most $(na)^2\Prb_a(|X-X_0|>\epsilon na)\lesssim ar/\epsilon^2$, where the probability includes space. Sum, use $r/L\to0$ and then let $\epsilon\downarrow0$. Equation~\eqref{eq:delayed} now supplies the quadratic term in \eqref{eq:tel}.

Start at depth $m$ with $A/(mp)$ and work backwards, changing the right endpoint parameter $\lambda$ of each block to $\lambda/(1+lp\lambda)$ on the left. Its reciprocal increases by $lp$, so the initial parameter is $A/((1+A)mp)$. Throughout, $\lambda\asymp_{A,\delta}(na)^{-1}$. Since $|G'_k|\le1$ and $|G''_k|\le E_k$, replacing $G_k(\lambda)-\lambda^2lpG'_k(\lambda)$ by the value at the left parameter costs at most
$C(lp)^2(\Lambda^3+\Lambda^4 E_k)$. By \eqref{eq:blockmom} the sum in shell mean is $O((L/n)/(na))$. Telescope \eqref{eq:tel} and use $G_0(y)=1-\ee^{-y}=y+O(y^2)$. Multiplying by $mp$ proves \eqref{eq:laplace}.
\end{proof}

\subsection{Small positive multiplicities}\label{sec:small}
The transform is bounded by the length of the support. For the opposite inequality we need a uniform spatial estimate. Put $S_j=\{Z_j>0\}$. For every interval $J\subset[0,1]$ and sufficiently small $p>0$,
\begin{equation}\label{eq:flat}
     \Bigl|\,|S_j\cap J|-P_j\,|J|\,\Bigr|\lesssim p\log(1/p)P_j
       \qquad(j\ge0).
\end{equation}
To see this, let $b=\lceil\log_4(1/p)\rceil$. By the middle overlap,
$P_j-P_{j+1}\le |S_j\cap[0,4p]|/4$. Until $[0,4p]$ expands to length at least $1/4$, only the first branch is possible. This takes at most $b$ steps, so $P_j-P_{j+1}\le4pP_{(j-b)_+}$. Induction gives $P_{j+1}\ge(1-8p)P_j$ because $(1-8p)^{-b}\le2$ for small $p$. For $j\ge b$ count images of $S_{j-b}$ with multiplicity over the $b$-letter prefixes. At each starting point the regular mesh at $p=0$ moves by at most $2p/3$, so the fraction of images in $J$ is $|J|+O(p)$. The total excess over the union is $P_{j-b}-P_j=O(bpP_j)$. This gives \eqref{eq:flat}. For $j<b$ use $1-P_j\le jp$.

For $\lambda>0$, $v=1-\ee^{-\lambda}$ and $y=1-v$, the estimate implies
\begin{equation}\label{eq:transfer}
 P_{m+l}\le G_m(\lambda)+P_l\big[G_m(\lambda)/v+Cp\log(1/p)\big].
\end{equation}
Indeed, on the support count $1-y^{Z_m}$ first, then bound the residual $y^{Z_m}$ by its sum over surviving prefixes. On a prefix interval pull $y^{Z_m}$ back to the unit interval, writing $H$ for this step function. The discrepancy $B_l(x)=|S_l\cap[0,x]|-P_lx$ vanishes at both ends. Integration by parts gives
\[
 \int_{S_l}H\dd x=P_l\int_0^1 H\dd x-\int_{(0,1)} B_l(x)\dd H(x).
\]
By \eqref{eq:flat}, the cost on returning to the prefix interval is at most $C4^{-m}p\log(1/p)P_l$ times the interior variation. At a jump with adjacent counts $b<c$, at most $b$ word interiors cross it, and
\[
 b|y^b-y^c|\le(c-b)b(1-y)y^b\le(c-b)/\ee ,
\]
since $y^b\le\exp(-b(1-y))$ and $\sup_{r\ge0}r\ee^{-r}=1/\ee$. Reversing the counts gives the same estimate. The sum of the count jumps in absolute value is at most $2\cdot4^m$. The main term is $P_l\int Z_m y^{Z_m}\dd x\le P_l G_m(\lambda)/v$. This proves \eqref{eq:transfer}.

\begin{proof}[Proof of \eqref{eq:survive}]
Since $P_n\ge G_n(A/(np))$, \eqref{eq:laplace} gives $\limsup\av{(1-npP_n)_+}\le1/(1+A)$ for every $A>0$. For the other side fix $0<\delta<1/2$, take $m=\lfloor(1-\delta)n\rfloor$ and $l=n-m$. Use $\lambda=A/(mp)$ in \eqref{eq:transfer}. We have $0\le G_m/v\le1$ by $\int Z_m=1$, and $mpv\to A$ uniformly. Thus \eqref{eq:laplace} gives $G_m/v\to1/(1+A)$ in shell $L^2$. Multiplying \eqref{eq:transfer} by $np$ and applying \eqref{eq:square} yields
\[
 \limsup\av{npP_n}\le\frac{A}{(1-\delta)(1+A)}+\frac{C_\delta}{1+A}.
\]
Let $A\to\infty$ and then $\delta\downarrow0$. Combining the upper mean with the vanishing lower tail proves convergence in $L^1$.
\end{proof}

\begin{rem}[Conditional multiplicity]\label{rem:conditional}
For a slope chosen uniformly in $I_a$, choose $x$ uniformly on $S_m(t)$ at that slope. For fixed $A>0$, the conditional Laplace transform at $t$ is
\[
 \frac{1}{P_m}\int_{S_m}\ee^{-A Z_m/(mp)}\dd x
       =1-\frac{mp\,G_m(A/(mp))}{mpP_m}.
\]
For each fixed $0<\delta<1$, on \eqref{eq:window} we have $mpP_m\to1$ in shell mean for $\delta n\le m\le n$, by applying \eqref{eq:survive} at depth $m$ with exponent $\gamma/2$. By \eqref{eq:laplace} the displayed transform converges in shell probability to $1/(1+A)$, hence also in shell mean by boundedness. Uniqueness and continuity of Laplace transforms give the exponential limit of mean one for this two-stage sampling rule. This reasoning makes no pointwise assertion at a fixed slope.
\end{rem}

\section{Why a fixed exterior interval has smaller order}\label{sec:exterior}

We now prove \eqref{eq:away}. The reciprocal estimate provided uniform integrability in \eqref{eq:ui}. We need a stronger bound on a set of directions of arbitrarily large measure. For these directions a third moment controls how often a uniformly chosen word lies in a large group of overlapping intervals.

\begin{lem}\label{lem:cubic}
There are compact sets $G_M\subset[1/3,1/2]$ increasing to a set of full measure such that
\begin{equation}\label{eq:cubicext}
             \int_{G_M}\int_0^1 Z_i^3\dd x\dd z\lesssim_M(1+i)^2 .
\end{equation}
Here $t=z/(1-z)$ in $Z_i$.
\end{lem}

\begin{proof}
Take $G_M=\{z\in[1/3,1/2]:g_\infty(z)\le M\}$, using the function in \eqref{eq:fourier}. Lower semicontinuity follows by Fatou's lemma. Repeated words in the cube cost at most $3\int E_i\dd z=O(i+1)$. For the distinct words it suffices to bound \eqref{eq:chart} uniformly in both split parameters, with $w=\ind_{G_M}$ and each test equal to $\ind_{[0,1]}$.

Append independent infinite tails to the six strings $U,V,W$ in the two coordinates, retaining all of $P$. Continue to write $H,z_0$ for the resulting infinite variables. For $j\ge0$ set $m(j)=\lfloor3j/4\rfloor$. Let $\mathcal E_j$ be the event that the digits through $m(j)$ and all of $P$ admit a continuation for which $\dist(z_0,G_M)\le C_0 4^{-m(j)}$. These events are nested. Choose a nonnegative smooth compactly supported function $\phi$ at least one on a large interval about zero. Write $\phi_j(y)=4^j\phi(4^jy)$ and $B_j=\E[\ind_{\mathcal E_j}\phi_j(H)]$. We show that $\sup_j B_j\lesssim_M1$ uniformly in $k$.

Positivity gives $B_{j+1}-B_j\le\E[\ind_{\mathcal E_j}(\phi_{j+1}-\phi_j)(H)]$.
Freeze the prefixes through $m=m(j)$, set $d=4^{-m}$ and $T=4^{j-m}$. For all large $j$, only prefixes with $|H_*|\le C_1d$ can contribute, since the variation of $H$ is $O(d)$ and the kernel supports have radius $O(4^{-j})$. On $\mathcal E_j$ replace $z_*$ in \eqref{eq:linear} by a point of $G_M$ at distance $O(d)$. This costs $O(d^2)$ in $H$, including the original Taylor error, hence $O(T^2)$ in the kernels. For the linear expression, Fourier inversion bounds the conditional difference by
\[
 d^{-1}\int\left|\widehat\phi(\xi/(4T))-\widehat\phi(\xi/T)\right|
                   |\widehat{\lambda_*}(\xi)|\dd\xi
 \lesssim_M d^{-1}T^{-\eta},
\]
where $\lambda_*$ denotes the conditional law with the angle replaced. Indeed the multiplier is bounded by $C(|\xi|/T)^\eta$ and the three factors satisfy the consequence of \eqref{eq:fourier} at the chosen angle.

By nesting and the plateau of $\phi$,
$d^{-1}\Prb(\mathcal E_j,\ |H_*|\le C_1d)\le B_m$. One can take $C_1$ to be the uniform variation constant plus one, choose the plateau larger than $C_1$ plus that constant, then choose the starting index so that the rescaled support radius is at most $d$. The probability bound thus multiplies the $O(T^2)$ error by $dB_m$ and cancels $d^{-1}$ in the Fourier bound. We have proved
\[
 B_{j+1}\le B_j+C_M(dT^2+T^{-\eta})B_m .
\]
Both terms are summable, since $dT^2=4^{2j-3m}\asymp 4^{-j/4}$ and $T^{-\eta}\asymp4^{-j\eta/4}$. Iterating the inequality for the running maximum bounds all $B_j$, since the finitely many initial bounds are independent of $k$.

At a contributing finite triple \eqref{eq:coordinates} forces $|H|\le q$ and $\dist(z_0,G_M)\le q$ before appending tails. Extending the strings changes both quantities by $O(q)$. Thus for large enough $C_0$ and plateau radius the integral in \eqref{eq:chart} is bounded by a constant times $B_s$. Summing over the $O((i+1)^2)$ patterns proves the assertion.
\end{proof}

\begin{proof}[Proof of \eqref{eq:away}]
For fixed $t$, bin the left endpoints at depth $m$ in half-open intervals of length $\Delta=4^{-m}$ with counts $b_i$. A uniform word sees its own bin size $B$ with weights $\Delta b_i$. Then
\[
 \E B=\Delta\sum_i b_i^2\ge E_m/4,\qquad
 \E B^2=\Delta\sum_i b_i^3\le8\int Z_m^3\dd x .
\]
The first inequality uses the two possible bins covering a point. The intervals from one bin fit in two cells and have total integral $\Delta b_i$, so Jensen's inequality gives the second. Suppose $E_m\ge d_0m$ and $\int Z_m^3\dd x\le K m^2$. Cauchy--Schwarz yields
\[
 \rho:=\Prb(B\ge d_0m/8)\ge d_0^2/(512K).
\]
The successful words fit in double cells of total length at most $16\rho/(d_0m)$. Consider $l$ successive disjoint blocks of $m$ digits. Sum the covers at the first success. The total length factor of the prefixes failing in each preceding block is $1-\rho$, and prefixes with no success retain their actual suffix support. Therefore
\begin{equation}\label{eq:bins}
 P_n\le16/(d_0m)+(1-\rho)^lP_{n-lm},\qquad lm\le n .
\end{equation}
This uses independence only of disjoint blocks in the uniform address space.

Take $l=\lceil\sqrt{\log n}\rceil$ and $m=\lfloor n/(2l)\rfloor$. On $[c,1]$ we have $E_m/m\to2D>0$ almost everywhere by Lemma~\ref{lem:local} and Proposition~\ref{prop:compact}. On $G_M$ the measure failing the cubic test is $O_M(1/K)$ by Lemma~\ref{lem:cubic}. The measures in $t$ and $z$ are comparable. With $M,d_0,K$ fixed, the first term of \eqref{eq:bins} times $n/\log n$ tends to zero. For the second, let $r=n-lm\ge n/2$ and $\rho_0=d_0^2/(512K)$. On the set $G$ passing both tests, $\rho\ge\rho_0$, whence
\[
 \int_G\frac n{\log n}(1-\rho)^lP_r\dd t
 \le 2\ee^{-\rho_0 l}\int_c^1\frac{rP_r}{\log r}\dd t=o(1).
\]
Here \eqref{eq:ui} bounds the last integral, and the uniform success probability supplies the decay. First choose $M$ large, then $d_0$ small and $K$ large. This proves convergence to zero in measure on the fixed interval. Uniform integrability now gives \eqref{eq:away}, since $L_n\le2P_n$.
\end{proof}

\setcounter{secnumdepth}{2}
\section{Reciprocal estimates on the compact slope intervals}\label{sec:cert}

The issue in Proposition~\ref{prop:compact} is division by $D_k$. Summable increments in $L^1$ alone say little about the reciprocal on the set where the denominator is small. We describe the analytic estimates, the form of a finite witness and the precise coverage used in the formal proof. The statements concerning the full families of witnesses below are invoked from the Lean supplement.

The eight rows of Table~\ref{tab:intervals} separate ranges where different estimates close. To see some of the geometry, set $t_k=1-4^{-k}$ for $k\ge1$. The distinct lower left corners $(3/4,0)$ and $(3/4^{k+1},3/4)$ at level $k+1$ have the same projection at $t=t_k$, since
\[
                 3/4=3/4^{k+1}+t_k(3/4).
\]
Thus exact overlaps occur at $3/4$ in row 2, $255/256$ in row 4 and $1023/1024$ in row 6. At the first slope $u=9/7$, and pairing digits one place apart changes the coefficients to $3/4$ and $9/4$. In rows 4 and 6 the higher inverse moments are useful only if one keeps track of the local size of the smoothed increment. Finally, as $t\uparrow1$, the two middle digits approach one another and merge at the endpoint. We use auxiliary digit probabilities in the last two rows. These examples explain the difficulty of uniform control. The precise endpoints are determined by where the certified inequalities apply.

\subsection{Two relative estimates}\label{sec:relative}
Put $\varphi(x)=(1-|x|)_+$ as before, $f_{b,z}=\dif_{3z}^b\varphi$, and fix a compact interval $J\subset(1/2,1]$ of positive length. The elementary comparison $\dif_u\varphi\ge\varphi/3$ gives $D_j\ge3^{-j}p>0$. To check the comparison use evenness, and for $0\le y=4x\le3$ keep just the terms
\[
 4\varphi(y)+2\varphi(y-u)+2\varphi(y-3+u)+\varphi(y-3)
 \ \ge\ (4-y)/3.
\]
For $0\le y\le1$, the first two terms are at least $4(1-y)+2(1-u+y)\ge3-2y$. For $1\le y\le u$ the second term is at least one. For $u\le y\le3-u$ the two middle terms sum to $4u-2$. For $3-u\le y\le5/2$ the last two terms are at least $2(4-u-y)+(y-2)\ge3-y$. From $5/2$ to $3$ use $y-2$ alone. Each of these bounds is at least $(4-y)/3$. For $3\le y\le4$ the extreme term suffices.
Define
\[
 R_{j,k}=D_j/D_k,\qquad T_m=\frac{\max(1,D_0,\ldots,D_m)}{D_m},
 \qquad \tau=9/16 .
\]
For integers $0\le b\le m$ one has
\begin{equation}\label{eq:relative}
 \int_J\left|\frac{D_{m+b+1}-D_{m+b}}{D_m}\right|^2\dd t\lesssim_J\tau^b .
\end{equation}
A spatial estimate with $q>0$, $\rho\ge1$, uniform in $z=t/(1+t)$ for $t\in J$, of the form
\begin{equation}\label{eq:spatial}
 \int_{-1+\epsilon}^{1-\epsilon}f_{b,z}(x)^{-q}\dd x
 \le C_{\epsilon,J}\rho^b\quad (0<\epsilon<1,\ b\ge0)
\end{equation}
gives for $0\le v\le q$ and $0\le b\le m$
\begin{equation}\label{eq:ratio}
              \int_J T_m^v R_{m,m+b}^q\dd t
              \lesssim_J \rho^b\int_J T_m^v\dd t .
\end{equation}

Here is the scale argument for these transfers. In the recursion $x\mapsto4x+iu+j(3-u)$ let $(i,j)$ have probabilities $(2-|i|)(2-|j|)/16$. Starting a fixed distance inside $(-1,1)$, we have
\[
 4^m\Prb(|x_m|<1)\lesssim_\epsilon f_{m,z}(x).
\]
Indeed, outside $[-3/4,3/4]$ a surviving path is forced to use one extreme shift, of probability $1/16$. Grouping by the last visit to this interval bounds the left side by a constant times
$4^{-m}+\sum_{j=0}^m4^{-(m-j)} f_{j,z}(x)$. Use $f_{m,z}\ge3^{-(m-j)}f_{j,z}$ to sum. The piecewise linear profile is positive in the interior. Bounding its derivatives by the surviving path count shows that its logarithmic derivatives in $x,z$ are $O_\epsilon(4^m)$ almost everywhere there.

Divide the $z$-interval into bins of size comparable to a small multiple of $\delta=4^{-m}$. All $D_j$, $j\le m$, and $T_m$ are comparable to their center values on each bin. For the moving start $3-6z$, each terminal state is
$x_m(z)=4^m(A_m-(A_m+B_m)z)$ with derivative of magnitude between $4/\delta$ and $8/\delta$. At the bin center one may keep just those prefixes ending a fixed distance inside the support and still retain half the weighted tent mass, by the surviving path estimate. On a sufficiently small bin these prefixes stay interior. Dropping the others, freezing the parameter in $f_{b,z}$ at the center while retaining $x_m(z)$, and applying Jensen to the negative power proves \eqref{eq:ratio} by the change of variable $x=x_m(z)$. The freeze costs a bounded factor because $b\le m$.

For \eqref{eq:relative} retain all prefixes active anywhere in the bin. Their probability is $O_J(\delta D_m)$ by the same last-visit argument. A visit to $[-3/4,3/4]$ somewhere in the bin puts the state in $[-13/16,13/16]$ throughout it if the bin is short enough. After leaving, only two extreme continuations are possible, one for each sign. For $H_z=f_{b+1,z}-f_{b,z}$, Jensen and the preceding change of variable bound the left side of \eqref{eq:relative} by
\[
 C_J\sum_I\delta\int\sup_{z\in I}|H_z(x)|^2\dd x
 \lesssim_J \norm H_2^2+\delta^2\norm{\partial_z H}_2^2 .
\]
The last norms integrate in $x,z$. In the proof of \eqref{eq:freeze} now use continuous $z$, so a pair of unit frequency boxes has mass $O(R^{-1})$. Estimate \eqref{eq:spectrum} also holds for the derivative of the digit transform by the same argument with two derivatives. For $e=0,1$, $T=4^b$, Plancherel gives
\[
 \norm{\partial_z^e H}_2^2\lesssim T^{-4}+
 \sum_{R=1,2,4,\ldots}R^{1+2e}\min(R,T)^{-2d}
        \min\{(R/T)^4,(T/R)^4\}\lesssim T^{1+2e-2d}.
\]
Here each derivative costs at most a factor $O(R)$ in the Fourier estimate, by differentiating the two digit factors and the last-digit multiplier. At low frequencies the last-digit difference and its $z$-derivative are both $O((R/T)^2)$. Indeed the symmetric last digit has total mass one and first moment zero for every $z$, so the constant and linear Taylor terms cancel before and after differentiation. The tent multiplier is independent of $z$. This preserves the fourth power after squaring. Recalling $d=\log_4(8/3)$ from Section~\ref{sec:energy}, we have $4^{1-2d}=9/16$. Since $\delta T\le1$, the derivative term obeys the same estimate after multiplication by $\delta^2$. This proves \eqref{eq:relative}.

\subsection{A criterion for reciprocal summability}\label{sec:summability}
For $i\ge1$ put $\mathfrak a_i=E_i(D_i^{-1}-D_{i-1}^{-1})_+$, $\mathfrak s_i=\int_J \mathfrak a_i\dd t$ and $V_k=1+\sum_{i\le k}\mathfrak s_i$. Then
\begin{equation}\label{eq:cost}
 \sum_{i\ge1}\mathfrak s_i<\infty\quad\Longrightarrow\quad
 E_j/D_k\le 2j+D_0^{-1}+\sum_{i\ge1} \mathfrak a_i\qquad(k\ge j).
\end{equation}
In fact $E_i/D_i-E_{i-1}/D_{i-1}=2+E_i(D_i^{-1}-D_{i-1}^{-1})$. Telescope to $j$, then hold the numerator fixed and use $E_i\ge E_j$ to continue to $k$. Similarly $T_m\le 1+D_0^{-1}+\sum_{i\le m}\mathfrak a_i$, by holding each earlier $D_j$ fixed. We record how the two principal tests give \eqref{eq:cost}.

\smallskip
\noindent\emph{Pointwise growth.}
Suppose $D_{m+l}\ge c(7/8)^lD_m$ for all $m,l\ge0$. Write $k=m+b$ with $b=\lfloor k/2\rfloor$, and $X=|D_{k+1}-D_k|/D_m$. For $R=E_{k+1}/D_k$ we have $R\lesssim_J(k+1)(8/7)^k$, $\int_J R\lesssim_J k+1+V_k$ and $\mathfrak a_{k+1}\lesssim R(8/7)^{b+1}X$. By Cauchy--Schwarz and \eqref{eq:relative},
\[
 \mathfrak s_{k+1}^2\lesssim_J(k+1)(k+1+V_k)(8/7)^{k+2b+2}\tau^b .
\]
Since $(8/7)^4\tau<1$, this yields $\mathfrak s_{k+1}\le c_k V_k$ with $\sum c_k<\infty$. Iterating $V_{k+1}\le(1+c_k)V_k$ proves convergence.

\smallskip
\noindent\emph{An inverse square moment.}
Suppose \eqref{eq:spatial} holds with $q=2$, $\rho=2309/2000$. The identity
\[
 T_n=\max\left(T_mR_{m,n},\,\max_{m<j\le n}R_{j,n}\right)
\]
with $m=\lceil n/2\rceil$ and \eqref{eq:ratio} give $\int_J T_n^2\lesssim_J(n+1)^C\rho^n$ by iteration along the halving sequence. For $n\ge2$ put $l=n-m$, $X=|D_n-D_{n-1}|/D_m$. On $D_n<D_{n-1}$ the relative loss $1-D_n/D_{n-1}$ is at most $\min(1,XR_{m,n})$. Use its square-root bound and H\"older with exponents $4,4/3$ to get
\[
 \mathfrak s_n\lesssim_J (2n+1)\tau^{l/4}
       \left(\int_J T_n^{4/3}R_{m,n}^{2/3}\dd t\right)^{3/4}.
\]
Here \eqref{eq:relative} was used with $b=l-1$. Expand the maximum and bound
$R_{j,n}^{4/3}R_{m,n}^{2/3}\le R_{j,n}^2+R_{m,n}^2$. By \eqref{eq:ratio} the integral is at most $C_J(n+1)\rho^l(1+\int_J T_m^{4/3})$. Interpolating the first and second moments of $T_m$ gives
\[
 \mathfrak s_n\lesssim_J(n+1)^C(\tau^{1/4}\rho)^l V_m^{1/2}.
\]
Since $(2309/2000)^4<16/9$, the same product argument applies.

\subsection{What a spatial certificate verifies}\label{sec:dual}
Let $\xi=(i,j)$, $w_\xi=(2-|i|)(2-|j|)$ and $s_\xi=iu+j(3-u)$. For a growth test it suffices to exhibit an even piecewise linear function $g\asymp\varphi$ with $\dif_u g\ge(7/8)g$ on the parameter interval. Iteration and positivity give the required bound. For an inverse moment take $g\asymp\varphi$ and a positive step function $a$ bounded above and away from zero on $[-1,1]$. Write $x_\xi=(y-s_\xi)/4$ and $r=g/\dif_u g$ in the interior. A sufficient test for \eqref{eq:spatial} is
\begin{equation}\label{eq:dual}
       \tfrac1{16}\sum_\xi w_\xi a(x_\xi) r(x_\xi)^{q+1}
                         \le\rho a(y)\qquad\text{a.e. }-1<y<1.
\end{equation}
Indeed put $\mc J(f)=\int_{-1}^1 a g^{q+1}f^{-q}\dd x$. Jensen applied to $f/g$ with weights $w_\xi g(4x+s_\xi)/(4\dif_u g(x))$ and the substitution $y=4x+s_\xi$ give $\mc J(\dif_u f)\le\rho\mc J(f)$. Iterate from $\varphi$. Restriction to $[-1+\epsilon,1-\epsilon]$ supplies the lower bound for $ag^{q+1}$ needed in \eqref{eq:spatial}.

Rational piecewise linear functions allow interval verification. For example, a growth inequality is affine on polygons cut out by the knots of $g(x)$ and of $g(4x+s_\xi)$ in $(x,u)$, so checking vertices suffices. In \eqref{eq:dual} a lower affine bound for the denominator and an upper bound for the numerator give a bound for the ratio by endpoint comparison on each linear piece. For $q=17/8$ a proposed nonnegative upper bound $B$ for $r^{25/8}$ can be tested by $r^{25}\le B^8$. The implementation also uses common parameter subdivisions to bound several terms together. Coverage and the direction of the inequalities are part of the verification. An estimate at the central parameter alone would leave the other slopes uncontrolled.

For example, the two witnesses indexed 208 and 209 in \code{DualRowsFirstGap.lean} apply on the respective intervals $1727\le1440u\le1728$ and $1728\le1440u\le1729$. Their common endpoint $u=6/5$ corresponds to $t=2/3$. The combined estimate \eqref{eq:spatial} with $q=2$ holds for every $z\in[1727/4320,1729/4320]$. The rate bound then covers $t\in(1727/2593,1729/2591]$, as expressed by \code{certified_rate_around_two_thirds}. This is an almost-everywhere conclusion on a neighborhood of $2/3$.

\subsection{Smoothed increments and changes of the digit law}
In rows 4 and 6 the proof uses the stronger spatial input \eqref{eq:spatial} with $q=17/8$, $\rho_*=1191/1000$. The smoothing step is important here. In the notation of \eqref{eq:operator}, replace $D_j$ by
\[
 d_j(t)=\frac{4^j}{4}\iint\psi\big(4^j(3-2u+x-y)\big)
                      \dd\mu_t(x)\dd\mu_t(y).
\]
Following \code{RefinedMomentKernelProfile.lean}, set $\psi=(\mc F^{-1}\chi)^2$. Here $\chi$ is smooth, even, nonnegative and nonincreasing on $[0,\infty)$. It equals one on $[-1/32,1/32]$ and vanishes outside $[-1/16,1/16]$. The kernel $\psi$ is nonnegative, bounded below near zero and has Fourier transform $\chi*\chi$ supported on $[-1/8,1/8]$. We first explain the uniform comparison $d_j\asymp_J D_j$. The support and nonnegativity of $\chi$ give a positive lower bound for $\psi$ on $[-2,2]$, by the cosine integral for $\mc F^{-1}\chi$. Each prefix counted by the tent in $D_j$ has a residual of magnitude at most one. After scaling, the remaining difference of two tails has magnitude at most one, giving the lower bound.

For the other direction let $Y=3-2u+x-y$ under the product measure above. For $0\le l\le j$,
\[
 \Prb(|Y|\le 4^{l-j})\lesssim_J 4^{l-j}D_{j-l}.
\]
Indeed the prefix of length $j-l$ must have residual of magnitude at most two. Each such residual vanishes at a parameter within $O(4^{l-j})$ by its derivative bound. Cover this enlargement by a fixed number of short bins and use the active-prefix estimate on each, with the logarithmic derivative comparison. The finitely many shallow depths are absorbed into the constant since $J$ is compactly contained in $(1/2,1)$.

At distance comparable to $4^{l-j}$ this gives a contribution $O_N(4^{(1-N)l}D_{j-l})$ by rapid decay, using the whole inner ball when $l=0$. Since $D_{j-l}\le3^l D_j$, the sum is $O_J(D_j)$ for large $N$. Beyond distance one the same conclusion follows from $D_j\ge3^{-j}p$. Thus we may sum reciprocal costs for $d_j$ and $1+2\sum_{i<j}d_i$, then compare both numerator and denominator with their original counterparts.

\smallskip
\noindent\emph{The gain from smoothing.}
Here are the estimates behind \code{refinedChosen_exterior_of_spatial} for $1/2<\inf J<\sup J<1$. Write $a_z=|\widehat{\mu_t}|^2$, $\kappa=\widehat\psi$ and $\Delta_b\kappa(\xi)=\kappa(4^{-b-1}\xi)-\kappa(4^{-b}\xi)$. The Fourier transform of the difference of the two smoothed spatial profiles is $a_z\Delta_b\kappa$. For $s=2,5/2$ put
\[
 \mathcal R_{s,b}(z)=\int_{\R}a_z^s|\Delta_b\kappa|^2\dd\xi,
 \qquad c_2=3/8,\quad c_{5/2}=847/2500,\quad \tau_s=4c_s^2 .
\]
On any bounded $z$-interval, $\int\mathcal R_{s,b}(z)\dd z\lesssim\tau_s^b$. To see the source of $c_s$, let $\mathcal B f(x)=\tfrac14\sum_{j=0}^3 f((x+j)/4)$ act on one-periodic functions. At $s=2$ one has $\mathcal B(\cos^4\pi x)=3/8$. At $s=5/2$ use the polynomial $P$ with coefficients in ascending order
\[
 10^{-8}(30632,-1362310,33029466,97943509,-39869503,10234596).
\]
Set $W(x)=P(\cos^2\pi x)$ and $V(x)=1-(17/5000)\cos(2\pi x)$. The two finite inequalities are
\[
 P(v)\ge v^{5/2}\quad(0\le v\le1),\qquad
 \mathcal B(WV)\le (847/2500)V.
\]
The first follows by expanding $P(x^2)-x^5$ in the Bernstein basis on subintervals of $[0,1]$ as in \code{RefinedMomentEnvelope.lean}. For the second, only frequencies $0,\pm4$ of $WV$ survive averaging. The minimum of $(847/2500)V-\mathcal B(WV)$ is $32944761/(2\cdot10^{12})$. Both signs can be checked by rational arithmetic.

Since $V$ is bounded above and below by positive constants, iteration bounds the mean of $\prod_{i=0}^{j-1} W(4^i x)$ by $O(c_{5/2}^j)$. As in \eqref{eq:fourier}, the two string factors and the Jacobian of $(\xi,z)\mapsto((1-z)\xi,z\xi)$ now give $O(4^jc_s^{2j})$ on a band of size $4^j$. The multiplier squared is $O(\min(1,4^{4(j-b)}))$ and vanishes above a fixed multiple of $4^b$. Summing gives the asserted bound.

To use the higher power, first observe that $\kappa=\chi*\chi$ is even and nonincreasing on $[0,\infty)$. Indeed, writing $\chi$ as an integral of indicators of its superlevel sets reduces the assertion to two centred intervals. Their overlap after translating one by $x$ decreases weakly with $|x|$. Thus $\Delta_b\kappa\ge0$, and we claim that
\[
 \int a_z|\Delta_b\kappa|^2\dd\xi\lesssim D_b .
\]
Indeed one power of the multiplier can be discarded by boundedness. Fourier inversion at zero then gives the difference of consecutive profiles there. In the recursion the central shift cancels and the two opposite pairs contribute $2d_b$. All other shifts have distance at least $c_J>0$ from $[-1,1]$. Rapid decay of $\psi$ bounds their total contribution by $O_{J,N}(4^b(1+c_J4^b)^{-N})$. For $N\ge2$ this is $O_J(D_b)$ since $D_b\ge 3^{-b}\min_J p$. Now use $d_b\asymp_J D_b$. Interpolating the first power with $s=5/2$ at power two gives $\theta=1/3$ on the first power. In particular Plancherel gives the weighted square estimate
\[
 \int_{\R}a_z^2|\Delta_b\kappa|^2\dd\xi
 \le\left(\int_{\R}a_z|\Delta_b\kappa|^2\dd\xi\right)^{1/3}
       \mathcal R_{5/2,b}(z)^{2/3}
 \lesssim D_b^{1/3}\mathcal R_{5/2,b}(z)^{2/3}.
\]
Thus the sharper base $\tau_{5/2}=0.45914176$ applies to the spectral factor. The remaining positive power of $D_b$ is essential in the next interpolation.

\smallskip
\noindent\emph{The split at half depth.}
Take $m=\lceil n/2\rceil$, $b=n-1-m$, $X=|d_n-d_{n-1}|/d_m$ and $Q_{i,j}=d_i/d_j$. The local form of this estimate, used in \code{RefinedChosenEarlySquare.lean}, gives on the bins $I$ of size comparable to $4^{-m}$ numbers $R_I$ with
\[
 \sum_I |I|R_I\lesssim\tau_{5/2}^m,\qquad
 \frac1{|I|}\int_I X^2\dd t\lesssim d_m(t_I)^\theta R_I^{1-\theta}.
\]
Here $t_I$ is the centre of the bin. The passage to the bins uses the moving-prefix change of variables from Section~\ref{sec:relative}. Compact Fourier support permits averaging the spectral bound over nearby parameters at scale $4^{-b}$, comparable to $4^{-m}$. The unweighted estimate at $s=2$ gives $\int_J X^2\lesssim\tau_2^m$.

Set $q=17/8$ and $\lambda=(q-1)/(q+2)=3/11$. In the positive reciprocal increment with numerator $1+2\sum_{i<n}d_i$, bound the relative loss by $\min(1,XQ_{m,n})\le(XQ_{m,n})^{2\lambda}$. Since $d_0$ is bounded below, it suffices to sum the integrals of
$Q_{i,n}(XQ_{m,n})^{2\lambda}$ for $i<n$. For $i\le m$ use $Q_{i,n}=Q_{i,m}Q_{m,n}$. Write $\langle f\rangle_I=|I|^{-1}\int_I f(t)\dd t$. The logarithmic derivative bound in Section~\ref{sec:relative} gives $D_r(t)\asymp_J D_r(t_I)$ for $r\le m$ on $I$. Since $d_r\asymp_J D_r$, both $Q_{i,m}$ and $d_m$ are comparable to their centre values there. The bin estimate in the passage from \eqref{eq:spatial} to \eqref{eq:ratio}, with $v=0$ and $n-m\le m$, gives $\langle Q_{m,n}^q\rangle_I\lesssim_J\rho_*^{n-m}$. Hence H\"older's inequality with $1+2\lambda=q(1-\lambda)$ yields
\[
\begin{aligned}
 \big\langle Q_{i,n}(XQ_{m,n})^{2\lambda}\big\rangle_I
 &\lesssim_J Q_{i,m}(t_I)\langle X^2\rangle_I^\lambda
                   \langle Q_{m,n}^q\rangle_I^{1-\lambda}\\
 &\lesssim_J \rho_*^{(1-\lambda)m}Q_{i,m}(t_I)
                   d_m(t_I)^{\theta\lambda}R_I^{(1-\theta)\lambda}.
\end{aligned}
\]
Replacing centre values by values on $I$ up to a constant, we factor the last three terms as
\[
 Q_{i,m}d_m^{\theta\lambda}R_I^{B}
 =R_I^B (Q_{i,m}^q d_i^{9/8})^{A} Q_{i,m}^{1-A-B},
 \quad B=(1-\theta)\lambda=\tfrac2{11},\quad
 A=\frac{B-\theta\lambda}{q-1}=\tfrac8{99}.
\]
To bound the middle factor, iterate the conditional inverse moment along doubling depths from $i$ to $m$, clipping the last one. The $O(\log(m+2))$ comparison constants cost a polynomial. This gives
\[
 \int_J Q_{i,m}^q d_i^{9/8}\dd t
 \lesssim (1+m)^C\rho_*^{m-i}(3/2)^{(9/8-21/20)i}.
\]
Indeed $\sup_J D_i\lesssim(3/2)^i$ by the strip count in \eqref{eq:frost} at scale $4^{-i}$ and the factor $4^i$ in \eqref{eq:tent}. The $L^{21/20}$ norms are uniformly bounded by interpolating successive differences with their $L^1$ decay in Lemma~\ref{lem:local}, since $(3/2)^{1/20}4^{-1/40}<1$. Comparability transfers both bounds to $d_i$. The case $i=0$ starts at depth one with a bounded initial ratio.

H\"older across the bins and reciprocal telescoping for $\int Q_{i,m}$ now give the first factor below, since $\theta\lambda-(21/20)A=1/165$. For $i>m$ apply the unweighted square bound on $J$ and use
$Q_{i,n}^{1/(1-\lambda)}Q_{m,n}^{q-1/(1-\lambda)}\le Q_{i,n}^q+Q_{m,n}^q$.
Both moments cost $O(\rho_*^m)$, giving the second factor. Thus the two bases are
\begin{align*}
 K_1&=\big[4(847/2500)^2\big]^{2/11}\rho_*^{8/11}
         \max\{\rho_*^{8/99},(3/2)^{1/165}\},\\
 K_2&=(9/16)^{3/11}\rho_*^{8/11}.
\end{align*}
The formal inequalities in \code{RefinedMoment.lean} give $\log K_1\le-27949/10^8$ and $\log K_2\le-297951/10^7$. If $\widetilde V_n$ is one plus the accumulated integral of positive reciprocal costs for the smoothed rates, the resulting bound is
$\widetilde V_n-\widetilde V_{n-1}\lesssim (n+1)^C\max(K_1,K_2)^m\widetilde V_{n-1}$. Both bases are below one, so the product argument of Section~\ref{sec:summability} applies.

\smallskip
\noindent\emph{Control of past maxima.}
There are two other regions where the relevant estimate is a polynomial bound for the preceding maximum,
\begin{equation}\label{eq:history}
 \int_J T_n^{q_*}\dd t\lesssim_J (n+1)^{C_J},
 \qquad q_*=10009/10000 .
\end{equation}
To see why this suffices, write $X=|D_n-D_{n-1}|/D_{\lceil n/2\rceil}$ and $T=T_n+T_{n-1}$ for $n\ge2$. The absolute reciprocal cost is bounded by
\[
 E_n|D_n^{-1}-D_{n-1}^{-1}|
 \le (2n+3) T\min(1,XT).
\]
Raise to $q=2001/2000$ and bound the power of the minimum by $(XT)^\epsilon$, $\epsilon=1/10000$. H\"older with exponents $2/\epsilon$ and $2/(2-\epsilon)$ is admissible since $2(q+\epsilon)/(2-\epsilon)<q_*$. Equations \eqref{eq:relative} and \eqref{eq:history} give a polynomial times an exponentially decreasing bound for the integral of the $q$th power. This implies \eqref{eq:cost}.

On the interval near $3/4$, the digit pairs in the estimate for \eqref{eq:history} are shifted by one place. To see the exact reindexing let
\[
 x_0=3-2u,\quad x_l=4x_{l-1}+u i_l+(3-u)j_l,\quad
 U'=\frac3{1+4t},\quad V'=3-U',\quad \Lambda=1+U'.
\]
Set $y_0=\Lambda x_0+U'j_1$ and $y_l=4y_{l-1}+U'j_{l+1}+V'i_l$.
Then $\Lambda x_m=4y_{m-1}+V'i_m$ for $m\ge1$. The last digit is independent of $y_{m-1}$. Averaging the tent over it gives
$\sum_{i=-1}^1(2-|i|)\varphi((4y+V'i)/\Lambda)/4\asymp\varphi(y)$
because $\Lambda+V'=4$ and $V'<2\Lambda$. The first digit remains random. Writing $\bar D_l=4^{l-1}\E\varphi(y_l)$, we have $D_m\asymp\bar D_{m-1}$. Thus the fifth inverse moment for the original coordinates controls the early maximum for the shifted recursion, up to a fixed factor and one index. The shift is used for the subsequent comparison of digit laws.

Near $t=1$ the two middle shifts approach equality. Here the auxiliary probabilities per digit pair in the four classes
\[
 (i=j\ne0),\quad (\text{exactly one zero}),\quad(i=-j\ne0),\quad(i=j=0)
\]
are respectively $(1/8,1/8,1/20,3/20)$ at one end of the interpolation and $(1/16,1/8,1/16,1/4)$ at the other. The latter is the original distribution. Call these laws $\nu_0,\nu_{192}$ and write $\nu_i=\exp(-\psi_i)\nu_0(\nu_{192}/\nu_0)^{i/192}$, where $\psi_i$ normalizes the sum. Fix a prefix law that gives positive mass to interior states and let $M_i$ be the expected terminal tent after appending $k$ digits with law $\nu_i$. The comparison used to pass from one law to the next is
\[
 M_i\ge \exp\big(-k[\psi_i+\alpha\psi_h-(1+\alpha)\psi_{i-1}]\big)
                    M_{i-1}^{1+\alpha}M_h^{-\alpha},
 \qquad \alpha=1/(i-1-h),\quad h<i-1 .
\]
Indeed $i+\alpha h=(1+\alpha)(i-1)$, so H\"older applied to the unnormalized weights gives the inequality. The auxiliary indices $h$ may be negative. This transfers a lower bound at $i-1$ and an upper bound at $h$ to a lower bound at $i$.

The shifted calculation uses the same interpolation with initial vector $(1/24,1/8,1/8,1/6)$ in the same order of classes. At step 192 both calculations recover the original independent digit pairs. We describe how the moment estimates and the finite comparisons yield an integrable tail.

Fix $w\ge1$ and split the history at $j=\min(n,\lceil\beta w\rceil)$, adding one to the ceiling before taking the minimum for the shifted calculation. The fifth moment estimate on the initial part, obtained by iterating \eqref{eq:ratio} as for inverse squares, is
\[
 \int_J T_j^5\dd t\lesssim (1+j)^C\rho_-^j.
\]
The pairs $(\beta,\rho_-)$ for rows 2, 7 and 8 are, respectively,
\[
 (6/5,23/10),\qquad (1033/1000,265930/10^5),\qquad
 (1033/1000,366947/10^5).
\]
Consequently the threshold $\exp((s+\beta\log\rho_-)w/5)$ is exceeded on a set of measure at most $C(n+1)^C\ee^{-sw}$, by Markov's inequality. A fixed multiplicative constant in the threshold absorbs the change of coordinates.

Discard the exceptional set at $s=1$ and separate the remaining histories into layers between successive thresholds $s,s'$ in a finite partition of $[0,1]$, with the lowest layer including all smaller values. On the layer beginning at $s$, the factor $\ee^{-sw}$ is already available. For a suffix of length $v$ let $F$ denote its normalized rate under one of the auxiliary laws. The conditional moment test on the covering bins has the form
\[
 \int_{\rm layer} F^r\dd t\lesssim(n+1)^C\ee^{-sw}\rho_r^v .
\]
Another application of Markov's inequality at $\exp((1-s)w/r)\rho_r^{v/r}$ gives exceptional measure $O((n+1)^C\ee^{-w})$. This supplies the upper bounds at the opposing indices $h$ in the interpolation.

For clarity, write $c_{ih}=\psi_i+\alpha\psi_h-(1+\alpha)\psi_{i-1}$. If the preceding lower bound for the normalized rate is $\exp(-Y_{i-1}w)$ and the opposing upper bound is $\exp(y_hw)$, the comparison up to $k\le B_iw$ requires a loss exponent at most
\[
             (1+\alpha)Y_{i-1}+\alpha y_h+c_{ih} B_i .
\]
Normalization by the prefix rate and the common factor $4^k$ preserve the comparison since the powers sum to one. The finite tables take a strict upper bound for this expression. They also check the analogous inequality for runs no longer than the prefix. Beyond the cutoff, one moves the earlier part of the run into the prefix and uses the short-run lower bound to divide the geometrically decreasing increment errors. More explicitly, let $m$ be the available prefix depth, $m\ge\beta w$, and put $\ell=\min(k,\lfloor(m+k)/2\rfloor)$. After transferring $k-\ell$ digits to the prefix, the remaining $\ell$ digits are no longer than that prefix. Write $S_i^\circ$ for the loss exponent in the short-run lower bound and $\delta_i>0$ for the decay exponent in the increment bound. Let $U_\ell$ denote the increment divided by the rate of the enlarged prefix. The square estimate gives $\int_J |U_\ell|^2\dd t\lesssim\exp(-2\delta_i\ell)$. Chebyshev's inequality at the threshold $\exp(w/2-\delta_i\ell)$ therefore costs $O(\ee^{-w})$ in measure for each choice of indices. Taking the union costs only a polynomial factor in $n$. Dividing by the short-run rate, bounded below by $\exp(-S_i^\circ w)$ in the same normalization, gives a relative error at most
\[
         C\exp\big((1/2+S_i^\circ)w-\delta_i\ell\big).
\]
With $b_i=(1/2+S_i^\circ)/\delta_i$ and $B_i=\max(b_i,2b_i-\beta)$, the tail starting at $k\ge B_iw+C_1$ is a geometric sum bounded by $1/4$ for a sufficiently large fixed $C_1$. The product of successive ratios is therefore bounded below by $3/4$. These short and long estimates, including the upper bounds used to start the induction, are the certificate inputs in this step.

At the original law the resulting bound is $\max_{j\le k\le n}D_k/D_n\lesssim\exp(Y_{192}w)$ outside the exceptional sets. For the earlier terms use $T_jD_j/D_n$. In each layer the checked inequality is
\[
 Y_{192}+(s'+\beta\log\rho_-)/5\le M,\qquad M=999000993/10^9.
\]
For example, row 2 uses six layers. On the first, $s'=194622/10^6$ and $Y_{192}=760178334/10^9$ in \code{LaggedHistory.lean}. The upper bound $\log(23/10)\le832909123/10^9$ puts the left side below $999000956/10^9$ on this layer. The other five layers obey the same upper bound. For the endpoint rows the corresponding comparison is \code{finalCost_sound} in \code{BalancedHistoryFinalCost.lean}.

Summing over the layers and possible restart indices gives
\[
 |\{t\in J:T_n(t)>C_0\ee^{Mw}\}|\lesssim (1+n)^C\ee^{-w}.
\]
For the moment of order $q_*$ the tail integral is therefore bounded by a polynomial times
\[
 \int_1^\infty\exp(-(1-Mq_*)w)\dd w,\qquad
 1-Mq_*=\frac{999061063}{10^{13}}>0 .
\]
This proves \eqref{eq:history}.

\subsection{Exact coverage and assembly}
Table~\ref{tab:intervals} gives the exact endpoints in the slope variable $t$, with six-place approximations below them. The first interval is always restricted to a compact subset away from $1/2$. Endpoints have measure zero for the rate inequalities. Spatial inequalities such as \eqref{eq:spatial} hold on closed parameter intervals, including the meeting points.

\begin{table}[!htbp]
\centering\small
\caption{Slope intervals, examples of exact overlap and estimates used.}\label{tab:intervals}
\newcommand{\slot}[2]{%
  \begin{tabular}[c]{@{}c@{}}
  $#1$\\[-2pt]
  {\footnotesize\color{ink}#2}
  \end{tabular}}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccccl@{}}
\toprule
Row & Left endpoint & Right endpoint & Example & Estimate\\
\midrule
1&\slot{1/2}{0.500000}&\slot{14809/19751}{0.749785}&\textemdash&Growth or inverse squares\\\addlinespace[4pt]
2&\slot{14809/19751}{0.749785}&\slot{118511/157969}{0.750217}&$3/4$&Shifted digit pairs\\\addlinespace[4pt]
3&\slot{118511/157969}{0.750217}&\slot{45989/46171}{0.996058}&\textemdash&Growth or inverse squares\\\addlinespace[4pt]
4&\slot{45989/46171}{0.996058}&\slot{6899/6925}{0.996245}&$255/256$&Smoothed rates, order $17/8$\\\addlinespace[4pt]
5&\slot{6899/6925}{0.996245}&\slot{27631/27665}{0.998771}&\textemdash&Growth or inverse squares\\\addlinespace[4pt]
6&\slot{27631/27665}{0.998771}&\slot{138221/138259}{0.999725}&$1023/1024$&Smoothed rates, order $17/8$\\\addlinespace[4pt]
7&\slot{138221/138259}{0.999725}&\slot{12287/12289}{0.999837}&$4095/4096$&Endpoint, outer interval\\\addlinespace[4pt]
8&\slot{12287/12289}{0.999837}&\slot{1}{1.000000}&$1$&Endpoint, inner interval\\
\bottomrule
\end{tabular*}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:compact} using the Lean formalization]
The predicate \code{exteriorRateBound} in the source gives the quotient bound in \eqref{eq:compact} on an interval open at the left. Strict positivity follows separately from the tent comparison.

For row 1 of Table~\ref{tab:intervals} the declaration \code{rate_certifiedPrefixThrough_14809_19751} supplies the compact restriction. The shifted estimate \code{laggedFirstGap_rate_actual} covers row 2.

For row 3 we use \code{rate_middle_after_short_components} to join the initial interval through $55/73$ to the remaining intervals. Among the remaining pairs, only the one with $u$-endpoints $1069/720$ and $45989/30720$ needs a separate proof. In slope coordinates this is \code{rate_middle_dual_hole14_actual}. Row 4 is \code{Power17J2Rate.exteriorRate}.

For row 5 the seven interior joins, in increasing order, are
\[
 \begin{gathered}
 68993/69247,\quad 4313/4327,\quad 34507/34613,\quad 69053/69187,\\
 13811/13837,\quad 1535/1537,\quad 17269/17291.
 \end{gathered}
\]
In particular \code{thirdOrdinaryRate} joins four certified blocks between $13811/13837$ and $1535/1537$. In row 6 the two intervals
\[
 [331615/331937,15353/15367],\qquad [2559/2561,6911/6913]
\]
use the order-$17/8$ implication above. The first combines two spatial estimates meeting at $10363/10373$. The second combines estimates meeting at $196579/196637$. The intervals to their left, between them and to their right have direct rate bounds in the three modules for the extended prefix, middle and tail. Rows 7 and 8 are joined by \code{BalancedSchedule.balancedEndpoint_rate_actual}.

The quotient bounds on adjacent intervals combine by taking a common larger constant and defining $W$ by pieces. Inside row 1, $41/55\approx0.74545$ is the left endpoint of the inverse-square block ending at $1231/1649$ in \code{CertifiedAdjacentRates.lean}. The assembly lemma takes an initial point at most $41/55$ so this block can always be attached. For $1/2<c<1$ start at $\min(c,41/55)$, join the intervals and restrict to $(c,1]$. The declaration \code{exterior_rates_of_order_pieces} implements this last operation. The accompanying file \code{Paper.lean} combines these inputs into the closed statement \code{Favard.Paper.compactRates}, and then applies the cubic estimate to obtain \code{Favard.Paper.exterior}. This proves the proposition and completes the three estimates used in Section~\ref{sec:reduction}.
\end{proof}

\setcounter{secnumdepth}{1}
\section{The numerical enclosure and the formal proof}\label{sec:formal}

\subsection{An enclosure using only rational operations}
Set $a_j=8^{-j}(1+16^{-j}/4)^{-3/2}$. To bound the first 26 terms take $Q=10^{30}$ and
\[
 b_j=\left\lfloor\sqrt{\left\lfloor
              \frac{Q^2}{64^j(1+16^{-j}/4)^3}\right\rfloor}\right\rfloor,
 \qquad S=Q^{-1}\sum_{j=0}^{25} b_j .
\]
Squaring the endpoints gives
\[
 S\le\sum_{j\ge0}a_j < S+\frac{26}{Q}+\frac8{7\cdot 8^{26}} .
\]
Write $\mathcal A_m(d)=\sum_{k=0}^{m-1}(-1)^k/((2k+1)d^{2k+1})$.
By the tangent addition formula, $\pi=16\arctan(1/5)-4\arctan(1/239)$. Thus
\[
 16\mathcal A_{24}(5)-4\mathcal A_{25}(239)<\pi<16\mathcal A_{25}(5)-4\mathcal A_{24}(239).
\]
Dividing the lower sum by the upper bound for $\pi$ and the upper sum by the lower bound, with the factor $18$, gives the strict inequalities of Theorem~\ref{thm:main}. The short program \code{check.py} performs these integer and rational operations. In the formal proof \code{Decimal.lean} uses separate rational bounds on the same 26 terms and bounds $\pi$ by iterated square-root inequalities.

\subsection{Correspondence with the formal statements}
The formalization uses Lean 4.36.0 with Mathlib revision \code{fc4f59e577fe}. The table lists entry points in the namespace \code{Favard}. The definitions of \code{cantor}, \code{angleLength}, \code{favardLength} and \code{coefficient} are in \code{Basic.lean}. In particular \code{favardLength} uses real Lebesgue measure of the image of the entire product and divides the angle integral by $\pi$.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical assertion & Formal declaration\\
\midrule
Folding for the angular weight & \code{finite_folding}\\
Convergence of the increments & \code{angular_density_convergence}\\
Localized second moment & \code{localized_energy_law}\\
Uniform shell bound \eqref{eq:rough} & \code{near_tiling_shell_bound}\\
One-step third moment \eqref{eq:third} & \code{shellStepThirdMoment_through_terminal_actual}\\
Transform at terminal depth & \code{terminalShellLaplaceLaw_real_actual}\\
Support recovery \eqref{eq:survive} & \code{normalizedShellRecovery_real_actual}\\
Shell coefficient & \code{mainShellLimit_real_actual}\\
Exterior cubic estimate, chart form & \code{exteriorFourierChartBound_actual}\\
Reciprocal bound \eqref{eq:compact} & \code{Paper.compactRates} and \code{energyIncrement_pos}\\
Fixed exterior limit \eqref{eq:away} & \code{Paper.exterior}\\
Order, limit and equivalence & \code{favard_order}, \code{favard_limit}, \code{favard_asymptotic}\\
Series and decimal bounds & \code{coefficient_eq_paper_series}, \code{coefficient_decimal}\\
\bottomrule
\end{tabular}
\end{center}
\medskip
The main declarations in \code{Results.lean} have no remaining certificate hypotheses. The last conditional theorem in \code{ThirdCertificates.lean} takes three interval estimates. The proof of \code{full_results} supplies them by \code{thirdOrdinaryRate}, \code{verifiedThirdGapBeforeInterior} and \code{thirdGapAfterMoment}. The file \href{https://github.com/alizeisnotalice/four-corner-favard-lean/blob/8d365dbafa154e08b92c37f61758d6128f1f98c9/verification/Paper.lean\#L88-L95}{\code{Paper.lean}} additionally exposes the two intermediate exterior statements and rewrites the main theorem with the second interval map $x\mapsto x/4+3/4$ and the positive exponent in the denominator of \eqref{eq:main}.

The continuous-test limits and logarithmic windows in Corollary~\ref{cor:atoms} follow by the argument of Section~\ref{sec:reduction}. These conclusions and the conditional law in Remark~\ref{rem:conditional} are deductions in this paper. The formal correspondence above concerns the specified Lean statements.

\subsection{Checking the proof}
The Lean source, finite certificates and verification instructions are available at
\begin{center}
\href{https://github.com/alizeisnotalice/four-corner-favard-lean}{\code{https://github.com/alizeisnotalice/four-corner-favard-lean}}
\end{center}
The \href{https://github.com/alizeisnotalice/four-corner-favard-lean/blob/8d365dbafa154e08b92c37f61758d6128f1f98c9/blueprint/README.md}{proof blueprint} links the mathematical steps to their Lean declarations. The final assembly is in \href{https://github.com/alizeisnotalice/four-corner-favard-lean/blob/8d365dbafa154e08b92c37f61758d6128f1f98c9/lean/Favard/Results.lean\#L33-L44}{\code{lean/Favard/Results.lean}}.

\smallskip
\noindent\emph{Source version.}
The \href{https://github.com/alizeisnotalice/four-corner-favard-lean/tree/8d365dbafa154e08b92c37f61758d6128f1f98c9}{source revision used for this paper} contains the Lean files, finite inputs and verification scripts. The manifest \code{verification/closure.tsv} records sizes and SHA-256 digests for the 31,475 local Lean source files imported by \code{Favard.lean}, counting the root. Of these, 31,472 are reachable from \code{Favard.Results}.

\newpage
\noindent\emph{Reproduction.}
From the repository root, run the following commands with the pinned Lean toolchain. Keep \code{computation} beside \code{lean}.
\begin{verbatim}
  export LEAN_NUM_THREADS=1
  P="$PWD/verification"
  python3 -B "$P/check.py" .
  cd lean
  lake exe cache get
  sh scripts/check_results.sh
  lake env lean -j1 -DElab.async=false "$P/Paper.lean"
  lake env lean -j1 -DElab.async=false "$P/Axioms.lean"
\end{verbatim}
The Python script checks the rational enclosure and source manifest. The shell script builds \code{Favard.Results} and checks the original geometric formulation. The last two commands check the additional statements and print the transitive axioms.

\smallskip
\noindent\emph{Trust and scope.}
For each of the five declarations in the last two rows of the table, \mbox{\texttt{\#print axioms}} reported exactly
\[
 \code{propext},\qquad\code{Classical.choice},\qquad\code{Quot.sound}.
\]
These reports show no dependence on \code{sorryAx}, a project-specific axiom or a native decision oracle. The finite checks use kernel reduction, including \code{decide +kernel}, and proof terms generated by tactics such as \code{ring}. A separate literal scan of the 31,475 \code{.lean} source files found neither \code{native_decide} nor \code{decide +native}.

The audit used existing compiled imports and the installed Lean kernel. On Apple silicon, loading the imports and running \code{Axioms.lean} with one Lean thread took 334 seconds with a peak resident set of 3.42~GiB. This measures the axiom check alone. The source comparison does not establish which sources produced those objects.

\smallskip
\noindent\emph{Full verification procedure.}
We have not verified a clean build from source or a fresh kernel replay of the entire certificate collection. To perform both checks, start in the \code{lean} directory of a fresh checkout with no project objects or external overlays. After obtaining the pinned dependencies, run
\begin{verbatim}
  export LEAN_NUM_THREADS=1
  lake build "+Favard:olean"
  lake env leanchecker --fresh Favard
\end{verbatim}
The build target includes every local module imported transitively by \code{Favard}. The bundled checker then replays declarations from the resulting objects in an empty environment using Lean's own kernel. The repository records earlier partial checks in \code{verification/README.md}.

\section*{Use of generative AI}
We used generative AI tools to help develop the mathematical arguments, generate finite certificates and formalize proofs in Lean~4. We also used OpenAI Codex to draft and revise the manuscript, compare mathematical statements with their Lean counterparts and write verification scripts. Section~\ref{sec:formal} describes the checks performed and their scope. The authors take responsibility for the contents of this paper.

\clearpage
\makeatletter
\def\@biblabel#1{\@defaultbiblabelstyle{#1}}
\def\bibsetup{}
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}